\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,graphicx,geometry,microtype,xcolor,hyperref,caption,enumitem}
\usepackage{url,placeins}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\definecolor{ink}{HTML}{19374B}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The Morphogenesis of Memory: What Search Can Reuse and Revision Must Preserve},pdfauthor={Justin Candler}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\setlist{itemsep=2pt,topsep=4pt}
\begingroup\fontencoding{T1}\fontfamily{lmr}\fontseries{m}\fontshape{n}\selectfont\endgroup
\DeclareFontShape{T1}{lmr}{m}{it}{<-> ec-lmri10}{}
\DeclareFontFamily{OMS}{lmsy}{}\DeclareFontShape{OMS}{lmsy}{m}{n}{<-> lmsy10}{}
\DeclareFontFamily{OT1}{lmr}{}\DeclareFontShape{OT1}{lmr}{m}{n}{<-> rm-lmr10}{}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareFontFamily{OML}{lmm}{}
\DeclareFontShape{OML}{lmm}{m}{it}{<-7> lmmi6 <7-9> lmmi8 <9-> lmmi10}{}
\DeclareFontShape{OT1}{lmr}{bx}{n}{<-> ec-lmbx10}{}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{0.58in}
{\Huge\bfseries The Morphogenesis of Memory\par}
\vspace{0.20in}
{\Large What Search Can Reuse and Revision Must Preserve\par}
\vspace{0.43in}
{\large Justin Candler\par}
\vspace{0.04in}
Nous Enterprises LLC
\par\vspace{0.41in}
\begin{minipage}{.94\linewidth}
\section*{Abstract}
\setlength{\parskip}{0.55em}
When can a memory change a decision, and when must a system preserve something that makes no difference to any decision it faces today? We study two ways that experience acquires a durable form. A spring network adapts its rest lengths as it settles. A reader combines reports into beliefs about an unknown graph.

On a fixed objective the learned lengths improved mean energy when both solvers refined their own proposals. With retrieval they chose the same stored solution on 631 of 684 queries. None of 114 graphs showed a gain above the specified $0.25\%$. On changed targets, permuting learned displacements changed every fixed-budget output, yet the estimated mean benefit of correct placement was just $0.0128\%$ (descriptive 95\% interval $-0.0305$ to $0.0561\%$). We bound the expected benefit of choosing among stored solutions after a random target change.

Revision exposes the converse possibility. In a finite matching model two histories have identical utilities for every action and the same unique optimum. Withdrawing the same named source leaves them with disjoint optimal actions. One bit of attribution resolves the ambiguity. In simulations with changing source accuracy, counts of positive answers captured much of the benefit of adaptation. We show when such counts conceal information that relations among answers reveal. A trace can influence every answer while conferring little advantage. A distinction invisible in every current answer can be indispensable for revision.

\medskip
\textbf{Keywords}\quad natural induction, memory, adaptive search, provenance, belief revision
\end{minipage}
\end{titlepage}
\hypersetup{pageanchor=true}
\pagenumbering{roman}
\setcounter{page}{2}
\pdfbookmark[1]{Contents}{contents}
\begingroup
\setcounter{tocdepth}{2}
\setlength{\parskip}{0pt}
\renewcommand{\baselinestretch}{1.20}\normalsize
\hypersetup{linktoc=all}
\tableofcontents
\clearpage
\endgroup
\pagenumbering{arabic}
\setcounter{page}{2}
\section{Introduction}

A spring network settles, its springs adjust to the configuration they have reached, and the network is disturbed again. Over many such cycles it can come to favor configurations that were once difficult to find. There is a much simpler way to make an old configuration easy to find. Save it.

The distinction matters to the interpretation of learning. If a system must regenerate its answer after every disturbance, a change in the forces that guide it can be valuable. A system allowed to remember a good answer can begin its next search there. Giving both systems that option changes the question we ask of adaptation. Can a modified search landscape still offer something that the best stored example cannot?

Now consider two witnesses who disagree. One reports that an edge is present in an unknown graph and the other reports that it is absent. Both witnesses have the same known accuracy. Under conditional independence and symmetric errors, the two likelihood ratios cancel. The current posterior is exactly what it would have been if neither witness had spoken. If the first witness withdraws the report, however, a reader must know which statement remains. Even perfect recall of the posterior before withdrawal cannot supply that information.

These examples point in opposite directions. Search can retain a detailed record of the past that the next decision never uses. Revision can require a detail that every present decision ignores. In each case the object of study is the relation between a representation and the operations available to its reader. In what follows, \emph{morphogenesis} refers to the formation of structure through repeated use. Our physical example concerns changes to spring rest lengths on a fixed graph. Our statistical example concerns how reports become aggregated, attributed and revised. We ask a common question of the two models without assuming a common learning mechanism.

We distinguish three claims. A difference in stored state has \emph{influence} if replacing it changes the response to a given input. It has \emph{value} relative to a comparator if it improves the relevant outcome after accounting for what each procedure can observe and spend. A distinction is \emph{necessary} for a family of tasks if identifying the two histories that differ in that respect makes some required response impossible. A single experiment rarely establishes all three.

A useful starting point is to imagine a reader with free access to everything the system has retained. It can always ignore an extra record. Why, then, should learning ever make performance worse? The spring network has no such freedom. Once a spring has changed length, its contribution to the force on a vertex changes whenever the network moves. An inference procedure that automatically multiplies a likelihood for each incoming report has a similar commitment. A second copy of a familiar report draws the conclusion further in the same direction. To understand the consequences of a trace, we need to know where in the computation it enters and whether the reader can decline to use it.

The spring studies let us intervene at two such points. We vary the objective that generates a proposal and the choice of which proposal to refine. The two operations make very different contributions to the endpoint. A change of target then lets us ask when retaining several good answers can substitute for adapting to a question that has only just arrived.

The evidence studies begin where a comparison of endpoints runs out. We give two readers the same value for every possible action and ask them to revise one contribution. The example leads to an exact price for losing attribution. When reliability itself must be inferred, the problem changes again. A statistic that tells us nothing about the hidden graph can be a good guide to the person describing it. Finally, we ask how the answer changes when a complete record survives elsewhere and the scarce resource is the number of times it can be consulted.

\section{What counts as learning from a previous solution?}
\label{sec:lit}

\subsection{Mechanical adaptation and the objective used to judge it}

The question of what a system remembers depends in part on what a reset erases. In Hopfield's associative network, the dynamics of the current activity pattern can recover a stored pattern from a partial cue \cite{hopfield1982neural}. Watson, Mills and Buckley showed how local changes serving individual components can produce associative behavior at the system level \cite{watson2011global}. A change in the relative frequency with which configurations recur is therefore interesting in its own right. If the configurations have different objective values, it also raises a second question. Which configurations become easier to reach?

Buckley and colleagues address that question directly in their study of natural induction \cite{buckley2024natural}. In their spring example the system repeatedly relaxes, then adjusts the natural lengths of its springs. Crucially, they restore the original lengths and relax again to assess what the learned dynamics have found. This last step avoids an easy victory. A set of springs allowed to fit any fixed configuration can eventually make that configuration look excellent under the modified lengths. The original lengths impose a common test.

There are two timescales in their account. A fast relaxation brings the masses toward mechanical equilibrium. Over a longer interval each spring under tension lengthens and each compressed spring shortens. In the idealization with fixed vertex positions, the difference between a spring's length and its evolving rest length decays exponentially. Our discrete update below reproduces that contraction for a chosen interval. We use a numerical optimizer for the motion of the vertices. Its sequence of line searches need have little resemblance to the physical path by which an assembly of masses settles.

We retain the original-objective test and change the information available to the competing search. The distribution of energies reached after training and the incremental value of learned lengths in a solver that retains a good incumbent are different quantities. An improvement in the former can coexist with a negligible change in the latter. The distinction also clarifies how our experiments relate to the evolutionary interpretation of natural induction \cite{watson2025evolution}. Our scores concern the usefulness of a particular bias over configurations. They cannot decide whether the same process explains the emergence of adaptation across biological scales.

Mechanical learning experiments make the role of the training environment especially clear. Hexner, Liu and Nagel induce a prescribed response by deforming a material while its bonds relax \cite{hexner}. In coupled learning, a contrast between free and constrained responses supplies local information about a desired output \cite{altman}. Our random resets supply neither an imposed trajectory nor a desired response. The signals available for consolidation are the configurations that the solver itself tends to find. A frequently encountered configuration can be mediocre. Reinforcing it can improve recall while reducing the opportunity for discovery.

Even the word \emph{capacity} has different meanings in these settings. Stern, Pinson and Murugan study how an elastic network can acquire additional stable configurations without destabilizing earlier ones \cite{stern}. In their sequential learning model, nonlinear force laws can protect older states that learning with nearly linear springs would overwrite. A solver that writes four coordinate vectors to an array avoids that interference by allocating four locations. Whether it can profit from the array is a question about retrieval. Whether one network could stabilize all four configurations is a question about its dynamics. Repeated success in recalling a single imprint settles neither question.

Architecture may matter as much as the local rule. Zarco and Froese found marked differences between modular and random recurrent networks in their study of self-optimization \cite{zarco}. Their result motivates a question about the alignment between a network's dependencies and its recurring tasks. Our dense random spring graphs do not test that interaction. They provide a setting in which the relation between local change and subsequent performance can be measured while the graph itself stays fixed.

\subsection{The competing explanation from optimization}

Iterated local search keeps a candidate, perturbs it, runs a local optimizer and decides whether to accept the result \cite{lourenco2001ils}. This makes it an unusually informative comparator. It has memory, can leave a local optimum, and need never modify the objective. A fresh multistart solver gives up one of those advantages each time it discards the incumbent. Beating multistart therefore leaves open how much of the gain an ordinary stored solution could provide.

A second distinction concerns the states a solver \emph{can} reach and the probability with which it reaches them. Local-optima networks describe how a neighborhood and a descent rule divide search space into basins \cite{ochoa2008basins}. Suppose a final deterministic descent $R$ always returns a fixed point, so $R(R(x))=R(x)$. An earlier learned transformation $S$ may change the distribution of $R(S(x))$ considerably. It can only put mass on the image of $R$. A solution absent from a finite baseline sample may simply have had a small basin. In a numerical search cut off after a fixed number of calls, even idempotence is questionable. An extra pass under the original objective is then a necessary control.

A useful alternative comes from basin hopping. Wales and Doye assign a trial configuration the energy of the local minimum reached by relaxing it \cite{wales}. A high point can then be an excellent proposal if the descent it initiates is particularly good. Our solver has time for only a bounded number of evaluations. We can ask whether a point improves under this finite refinement, but we cannot identify a distinct local minimum from a difference between two returned arrays. This distinction matters especially after a change of target, where the first and second evaluations of a proposal can suggest quite different conclusions.

\subsection{What the reader is allowed to ask}

Morris, Bransford and Franks asked people to process words for meaning or rhyme and then changed the recognition test \cite{morris}. Semantic processing gave the advantage on a standard recognition test. Rhyme processing gave the advantage when recognition itself turned on rhyme. The reversal makes a methodological point relevant here. If training is ranked by performance on only one test, a property of the relation between study and test can be mistaken for a property of the stored trace alone.

A related problem arises in the theory of information. Blackwell orders experiments by the decisions they support across classes of decision problems \cite{blackwell}. Our comparisons fix much smaller families of actions and often restrict the reader's computation. Equality under a single scoring rule gives little reason to expect agreement after the action set or the information available to the reader changes.

The information bottleneck method makes the choice of relevance explicit by asking how much information a compressed representation of one variable retains about another \cite{tishby}. A reader estimating the current matching and a reader asked which report to withdraw have different targets of relevance. The first may compress away all source names at no predictive cost. The second may need enough information to recover an arbitrary member of a family of contributions. Even a small average loss on a mixture of the two tasks could hide failure on every rare withdrawal. We therefore consider both expected performance under a specified law and exact response to every admissible request.

The distinction becomes sharper for sequences. Predictive state representations describe state through predictions of future tests conditioned on actions \cite{littman}. Computational mechanics groups histories by the distributions of futures they induce \cite{shalizi}. The deterministic counterpart groups histories that give identical answers to every allowed continuation \cite{nerode1958linear}. A withdrawal is a particularly revealing continuation because it singles out the source of a contribution. A state can predict the next unlabelled observation perfectly well for the task at hand and still fail this test.

A physical experiment puts substance behind this formal distinction. Keim and Medina prepared a disordered solid by progressively reducing the amplitude of shear cycles \cite{keim}. After this preparation, a cycle at 3\% strain and a sequence at 4\% followed by 3\% both left a recognizable memory at 3\%. Increasing the amplitude during readout revealed the earlier, larger cycle in the second preparation. Reversing the order of writing changed what survived. A single well-chosen measurement could demonstrate memory and still understate what had been retained. The readout cycle itself moves the material. Our independent spring queries start from a frozen training record, so they cannot establish a comparable hierarchy of mechanical memories.

Levin's account of memory emphasizes that the meaning of a retained trace depends on the system interpreting it \cite{levin2024self}. We make one limited aspect of this idea explicit. We change a reader's access to a stored candidate, or change the question asked of a posterior, and identify what the resulting response can and cannot tell us about the stored state.

A biological experiment illustrates the logic of the comparison. Durant and colleagues observed apparently normal planarians whose subsequent regeneration differed from that of untreated animals \cite{durant}. Present anatomy alone did not identify the distribution of outcomes after another injury. The analogy concerns the choice of observation. Matching current outputs can hide different responses to a later intervention. Regeneration is stochastic and involves living tissue. Our source example below uses a deterministic update rule and allows us to say precisely what information the next intervention requires. The experiment supplies no evidence that either of our computational mechanisms operates in the animal.

\section{When a stored solution displaces a learned proposal}
\label{sec:search}

\subsection{Two ways to retain a configuration}

For an undirected graph with $m$ edges, write $x_i\in\mathbb R^2$ for the position of vertex $i$ and $\ell(x)$ for the vector of smoothed edge lengths. With unit stiffness and target lengths $q$, the energy is
\begin{equation}
 \ell_{ij}(x)=\sqrt{\|x_i-x_j\|^2+10^{-24}},\qquad
 E_q(x)=\tfrac12\|\ell(x)-q\|^2 .
 \label{eq:energy}
\end{equation}
Training starts with unit lengths $\mathbf{1}$ and zero displacement $d$. After relaxation to a selected training point $x$, accommodation changes the displacement by
\begin{equation}
 d\leftarrow(1-\alpha)d+\alpha(\ell(x)-\mathbf{1}).
 \label{eq:update}
\end{equation}
A future search can use $q+d$ for its first pass. A second pass uses $q$, which also governs the reported energy. The alternative way to retain experience is to store the coordinates of a solution with low energy. A stored configuration competes directly with the proposal from the first pass.

The displacement has an instructive closed form. If $x_1,\ldots,x_t$ supplied the updates, then
\[
 d_t=\alpha\sum_{j=1}^t(1-\alpha)^{t-j}\bigl(\ell(x_j)-\mathbf 1\bigr).
\]
Each edge carries a weighted history of its own deformation. Consider an edge stretched in one configuration and compressed in the next. Its two contributions can largely cancel even if each full configuration would be worth recovering. Conversely, a modest extension common to many configurations can accumulate. The rest lengths preserve correlations across edges insofar as those correlations survive this averaging. They provide no address at which to look up a particular visit.

For the four updates at rate $.02$ used below, the original lengths still carry weight $.98^4\simeq.9224$. This is a weak change in parameters. It need not be a weak perturbation of the trajectory near a boundary between basins. It also gives a specific reason for caution about longer training. Favoring the configurations already reached changes the distribution of the next training point, so an extrapolation based on averaging independent examples misses the feedback in the update.

The two forms of retention have quite different local guarantees. Holding $x$ fixed, the update multiplies its own squared residual under the training lengths by $(1-\alpha)^2$. It says nothing about the quality of $x$ under the original objective. To see why, let $L=\mathbf{1}+d$, let $u=\ell(x)$ and $v=\ell(y)$. Replacing $L$ by $(1-\alpha)L+\alpha u$ changes the gap $E_L(y)-E_L(x)$ to
\[
 (1-\alpha)\{E_L(y)-E_L(x)\}+\tfrac{\alpha}{2}\|v-u\|^2.
\]
Thus for $0\leq\alpha\leq1$, accommodation preserves a weak preference for $x$ over $y$ under the adjustable lengths. It can also create that preference when $x$ was initially worse. This asymmetry makes consolidation a serious alternative explanation for apparent discovery. Theorem~\ref{math:gap} and Proposition~\ref{math:capture} give the weighted identity and the threshold at which a preference reverses.

\subsection{What the preliminary comparisons established}

In a three-graph panel of 300-vertex networks, training repeatedly on a single imprint recovered its initial readout on 2,990 of 3,000 attempts. None improved on the best solution in the finite untrained reference while also being geometrically distinct from it. Training on successive relaxed configurations at $\alpha=.02$ produced 2,269 such observations. The comparison shows that repetition and access to useful unfamiliar configurations can be separated experimentally. The reference sample cannot establish whether any basin was genuinely new.

An exact binary analogue illustrates the qualification. On each connected labelled graph with five vertices we assign a bit to each vertex and penalize uncut edges. A relaxation flips the bit giving the largest strict improvement, breaking ties by the smallest index. After a training relaxation we move each unit target halfway toward its realized binary edge length. We relax a new state under these lengths and finish under the original objective. Over all 728 graphs and all $32^2$ ordered training and test starts per graph, accommodation lowered mean energy on 58 graphs, raised it on 450 and tied on 220. Retaining the better of the original training and test solutions reduced mean energy relative to accommodation on 520 graphs and tied on the other 208. The final descent is idempotent here. Its basin weights can change even though its set of possible endpoints cannot expand (Theorem~\ref{math:assay-thm}).

The choice of comparator also mattered in continuous space. With four completed training updates on sixteen graphs, the learned search beat two-start multistart on fourteen (Holm-adjusted directional sign test $p=.0063$), but beat a perturbed incumbent on only two. A separate short-deadline comparison on twelve graphs failed to complete four updates on any graph. These outcomes motivated a test in which training history and access to the same incumbent could be held fixed. Appendix~\ref{app:design} gives the preliminary designs and resource limits. Table~\ref{tab:prebudget} reports all the comparisons, including those that favored the controls.

These comparisons suggest three explanations for an apparent gain. Repeated relaxation can help simply by spending more evaluations. A good configuration can help because it is available again. Finally, the pattern of displacements across named edges may favor useful trajectories from starts that have never been seen. A second pass with the original lengths controls the opportunity to spend evaluations. A common incumbent controls the opportunity to reuse an answer. Permuting the displacements preserves their histogram while breaking their attachment to particular edges. This last control asks whether the placement matters. It also disrupts any relation between the magnitude of a displacement and the local topology, so it cannot identify which feature of the placement was useful.

\subsection{A matched experiment on a fixed objective}

We drew 114 independent graphs with 300 vertices and edge probability $.5$. Four training resets precede six queries on each graph. Each start has independent uniform coordinates in $[-1,1]$, centered at the centroid. The first training pass relaxes under the current lengths, and the second under unit lengths. The first endpoint supplies the update in (\ref{eq:update}) at rate $.02$. The lowest-energy second-pass solution supplies the incumbent. All six primary factorial conditions have access to the same training history. No query updates that history.

At query time the first pass uses learned lengths, a within-graph permutation of those lengths, or unit lengths. For each choice we either pass the proposal directly to the second search or compare it under unit lengths with the stored incumbent. In the latter case the lower-energy point receives centered Gaussian perturbation with input standard deviation $.16$. A tie goes to the proposal. Both conditions return the best point evaluated in the second search. This prevents a trained solution from winning merely because it was already stored.

Each limited-memory BFGS search uses at most 128 joint energy and gradient evaluations, including rejected line-search steps. We charge separate boundary and final assessments. Early termination forfeits unused calls. Twenty tuning graphs selected $.16$, the largest scale tested, for the unit-length procedure. Twenty disjoint pilot graphs set a three-second safety cutoff. The protocol, code and seeds were hashed locally before the main run. There was no external registration. The primary arms ran in randomized order within each graph.

For graph $i$ let $\bar E_{i,C}$ and $\bar E_{i,T}$ denote the means of the six final energies under comparator and treatment. For the two 114-graph studies we define gain as
\begin{equation}
 G_i(C,T)=100\left(1-\frac{\bar E_{i,T}}{\bar E_{i,C}}\right).
 \label{eq:gain}
\end{equation}
Positive values favor treatment. A practical win requires valid trajectories, a positive comparator mean and $G_i>0.25$. The prespecified primary comparison uses learned versus unit lengths with incumbent selection and perturbation enabled. The one-sided binomial test at level $.025$ requires 68 wins to reject a win probability of at most one half. At a true probability of $.65$ its planned power is $.9015$. This tests the frequency of a specified improvement. A small positive mean need not imply frequent practical wins.

\subsection{Where the proposals become indistinguishable}

All 114 pairs were valid. Fourteen graphs improved, 18 worsened and 82 tied exactly. The largest gain was $0.249252\%$. Consequently no graph cleared the margin, with an exact two-sided 95\% interval of $[0,.03184]$ for the practical-win probability. The mean gain was $0.00177\%$ (descriptive paired 95\% interval $[-0.00750,0.01104]\%$). Mean process times including training were $.876$ and $.877$ seconds for learned and original lengths, respectively. Mean evaluation counts were 2,481.3 and 2,483.8. Of 2,280 passes per arm, 1,937 and 1,945 exhausted the call allowance. These are finite search results, without a guarantee of convergence.

The prevalence of exact ties was more informative than the small mean. In 631 of 684 paired queries both methods selected the same incumbent. Identical noise and a deterministic second pass then forced identical outputs. In the other 53 queries the final energies differed. Every graph with six common selections tied. An apparent lack of effect can therefore have a precise procedural explanation even when the proposals differ.

For a uniformly chosen graph--query pair $(i,j)$ let $Z_{ij}=100(E_{ij,C}-E_{ij,T})/\bar E_{i,C}$ and let $A$ denote different inputs to the final search. Under the common deterministic readout, $Z=0$ outside $A$. With equal query counts the empirical mean gain is exactly
\[
 \overline G=\Pr_{\rm emp}(A)\,\E_{\rm emp}[Z\mid A]
\]
when $A$ occurs. Here the first factor was $53/684$ and the conditional mean was about $0.02285$ percentage points. Thus the small overall gain reflects both infrequent disagreement and little average benefit when the inputs differed. The second factor describes a selected subset of queries and has no randomized subgroup interpretation. A small first factor does not preclude a large benefit on a rare query.

\begin{table}[htbp]
\centering\small
\caption{Which operation removes the first-pass advantage? Each row compares learned with original lengths on the same 114 graphs. Intervals are descriptive paired 95\% intervals in percentage points. Only the last row is the original primary comparison.}
\label{tab:selection}
\begin{tabular}{llrrr}
\toprule
Use incumbent & Add noise & Mean gain (\%) & Interval & Tied queries\\
\midrule
No & No & 0.1509 & $[0.1087,0.1930]$ & 0/684\\
No & Yes & 0.1093 & $[0.0703,0.1482]$ & 0/684\\
Yes & No & 0.0056 & $[-0.0050,0.0161]$ & 631/684\\
Yes & Yes & 0.0018 & $[-0.0075,0.0110]$ & 631/684\\
\bottomrule
\end{tabular}
\end{table}

The original design changed selection and perturbation together. To identify which operation produced the ties, we crossed them on the same graphs after inspecting the results. All 456 overlapping graph means reproduced exactly. Selection alone reduced the mean advantage by 0.1453 percentage points (paired interval $[0.1051,0.1855]$). Noise alone reduced it by 0.0416 points ($[0.0181,0.0651]$). Once the incumbent was available, adding noise changed the contrast by just 0.0038 points ($[-0.0003,0.0079]$). These post hoc comparisons locate the change at the selection step. They do not imply that allowing selection increased absolute energy.

Without selection or noise, learned lengths beat their permuted counterparts on 82 graphs with a mean gain of $0.1339\%$. The advantage over unit lengths shrank to $0.0100\%$ when only shared edges inherited learned lengths on a new independent graph. With selection and perturbation enabled on the original graphs, gains at one, six and 24 queries were $-0.00598\%$, $0.00177\%$ and $-0.00010\%$. These nested horizons give little indication of a growing advantage with reuse.

The choice of search procedure matters more than the small differences within the matched comparison. With selection and perturbation, the learned procedure beat two independent starts on all 114 graphs (mean gain $0.8592\%$). Against a conventional procedure that trained its own incumbent, it won only 33 times (mean gain $-0.2091\%$). These controls could return the best result across passes and used different training rules. They tell us which procedure a practitioner might choose, while the matched comparison isolates the effect of changing the first objective.
The important ambiguity in a comparison with fresh starts is now visible. Even if the learned first pass were replaced by a procedure with no advantage at all, the trained solver would often enter the final search with a point that its opponent had never had a chance to see. The common-incumbent comparison removes that informational advantage. It also gives the learned proposal very few chances to matter. The natural next test is to weaken the incumbent by changing the problem it has to solve.
\FloatBarrier
\section{When the objective changes}
\label{sec:shift}

An incumbent dominates only while it remains competitive. The next experiment puts the incumbent at a disadvantage deliberately. The vertices and edges stay fixed, but the preferred length of each spring can change. A solver that starts afresh sees the new target during optimization. A retrieved coordinate vector first has to compete as it stands.

Work on evolutionary search in changing environments suggests a different use of the same archive. Yang retrieves a successful individual and introduces mutations of it into the population \cite{yang}. The remembered solution contributes descendants. In our primary test it must first win a competition against a point that has already adapted to the new target. These two policies give very different answers to the question of when an old solution should be abandoned. We start with direct competition because it lets us see exactly when the archive is consulted and when it changes the result.

\subsection{A transfer test with a common time allowance}

We used 114 previously unused graphs from the same 300-vertex distribution. After four unit-target training resets, we generated six independent target vectors per graph by assigning half the edges target length 1.2 and half 0.8, leaving one at unity if necessary. Each assignment was uniformly permuted. Both procedures received the same target, fresh start and noise for a given query. Each began from its own frozen training state. One additional query with unit targets served as a descriptive comparison.

Both procedures stored the selected coordinates from each of four training episodes. The fixed procedure kept $d=0$. The adaptive procedure updated $d$ at rate $.02$ from the refined second-pass endpoint during training, even when that endpoint lost the final comparison. On a query the first pass optimized $E_{q+d}$ from a fresh start. The reader evaluated its proposal, the start and all stored points under $E_q$. It perturbed the best point with centered Gaussian noise of input standard deviation $.08$ and optimized $E_q$ again. The best scored point, including the unperturbed choice, could win.

The primary comparison allotted 28 milliseconds of process time per training reset and per query. A compiled limited-memory BFGS routine used eight curvature pairs, Armijo backtracking and a common 1.5 millisecond reserve for final work. The clock included scoring, displacement construction, selection, verification and storage. Ties, missing records, invalid trajectories and deadline failures counted as nonwins. The graph-level practical margin and required count were again $0.25\%$ and 68 of 114. The second comparison fixed the search allowance at 128 evaluations per pass. Because the training endpoint, bank size, solver, perturbation and return rule also changed from Section~\ref{sec:search}, a difference between the two studies cannot be attributed to the target shift alone.

\begin{table}[htbp]
\centering\small
\caption{Performance on shifted targets. Positive gain favors the learned displacement. The first two rows compare entire procedures. The last two hold the adaptive coordinate bank fixed and permute only its displacement vector. The intervals describe paired graph means.}
\label{tab:shift}
\begin{tabular}{lrrr}
\toprule
Comparison & Mean gain (\%) & 95\% interval & $G_i>0.25$\\
\midrule
Timed against fixed & 0.0636 & $[0.0130,0.1142]$ & 27/114\\
Fixed calls against fixed & 0.0444 & $[-0.0059,0.0947]$ & 23/114\\
Against permutation, first pass & $-0.2877$ & $[-0.3366,-0.2387]$ & 1/114\\
Against permutation, final & 0.0128 & $[-0.0305,0.0561]$ & 20/114\\
\bottomrule
\end{tabular}
\end{table}

All primary pairs were eligible. The learned procedure reduced mean energy on 69 graphs. Only 27 gains exceeded the required margin. A descriptive interval for the mean excludes zero, yet the specified frequency of useful improvements was missed by a wide margin. A timed repeat on the same graphs yielded 19 practical wins. Processor scheduling and the number of completed evaluations matter when effects are this small. We use the fixed-call traces below to examine the mechanism.

\subsection{The change in what the solver actually used}

On the additional unit-target query the fixed and adaptive solvers chose a stored point before perturbation on 110 and 111 of 114 graphs, respectively. Under shifted targets neither chose one on any of 684 queries. The first-pass proposal won every time. Timed runs showed the same pattern, with 110 and 113 selections on unit targets and zero under shift. The single unit query and six shifted queries used different starts. These counts describe selection within the experiment, without treating individual queries as independent replicates.

To test whether the stored points mattered in some less visible way, we exchanged the two banks while holding the first-pass displacement fixed. Their contents differed on 51 of the 114 graphs. For both directions of exchange, the digests of the final coordinate arrays matched on all 684 fixed-call queries, including all 306 with different banks. Permuting the displacement vector instead changed the returned coordinates and scalar energy on every query. The advantage of the learned assignment over permutation was nevertheless small and uncertain after refinement (Table~\ref{tab:shift}). Moreover, on the true objective the learned assignment did \emph{worse} at the first endpoint. The second search erased most of this disadvantage.

A displacement permutation can send the first search to a worse point from which the second search makes more progress, or to a better point from which little further improvement is possible. This is why the distinction drawn by basin hopping is consequential here \cite{wales}. Judged at the end of the first pass, the learned placement incurs a clear penalty relative to permutation. Judged by what the two searches deliver together, the sign remains uncertain. Neither conclusion identifies the number of basins visited. The same basin approached along different finite trajectories can produce two distinct endpoints.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/selection.pdf}
\caption{Stored coordinates and learned displacements under changed targets. Left, each point is the smallest first-pass margin over six shifts for one graph and one procedure, sorted separately. The dashed line is the illustrative threshold in Proposition~\ref{prop:bank}. Right, each point represents one graph. Using the learned placement can improve the refined result even if the first proposal was worse. Percent gains use the permuted comparator at the corresponding stage.}
\label{fig:shift}
\end{figure}

\subsection{Why four stored points may all lose}

There is a simple reason to expect this change in selection. Let $r(x)=\ell(x)-\mathbf{1}$ and write the new target as $q=\mathbf{1}+\delta$. For balanced random shifts of magnitude $a$,
$h=\|\delta\|^2=2a^2\lfloor m/2\rfloor$ is fixed. Expanding the energy gives
\begin{equation}
 E_q(x)=E_{\mathbf{1}}(x)+h/2-\langle r(x),\delta\rangle .
 \label{eq:shiftenergy}
\end{equation}
Each configuration chosen before the shift pays the same expected increment $h/2$. In particular, the expected energy gap between two fixed candidates is unchanged. Retrieval after seeing the target can still help. A reader can take the point whose residuals happen to align best with the shift. How much alignment can it expect to find in a small bank?

\begin{proposition}[Competition from a fixed bank]\label{prop:bank}
Condition on a graph and a bank of $k\geq1$ points chosen before the independent balanced shift, with $E_{\mathbf{1}}(x_i)\leq U$ for all $i$ and $U,a>0$. Put $b=\min_i E_{\mathbf{1}}(x_i)+h/2$. For $z>0$,
\[
 \Pr\!\left\{\min_i E_q(x_i)\leq b-z\right\}
 \leq \min\left\{1,k\exp\!\left(-\frac{z^2}{8a^2U}\right)\right\}.
\]
The same bound holds for the joint event that the bank matches or beats a target-dependent proposal of energy $Y$ and $b-Y\geq z$.
\end{proposition}
\begin{proof}
For odd $m$ choose the zero coordinate uniformly. Pair the remaining indices uniformly and assign opposite signs to each pair by independent fair orientations. Exchangeability gives exactly the uniform balanced law. This pairing argument for restricted random signs follows Spektor \cite{spektor}. Conditional on a pairing, a fixed residual vector $r$ has inner product $a\sum_{(u,v)}\epsilon_{uv}(r_u-r_v)$ with the shift, where the $\epsilon_{uv}$ are independent fair signs. Since
\[
 \sum_{(u,v)}(r_u-r_v)^2\leq 2\|r\|^2\leq4U,
\]
the product of the corresponding hyperbolic cosines is at most $\exp(2t^2a^2U)$ at argument $t$ for the moment generating function. Applying the exponential Markov inequality with $t=z/(4a^2U)$ gives the stated single-point tail \cite{hoeffding}. By (\ref{eq:shiftenergy}), any point reaching $b-z$ must have inner product at least $z$. Taking the union over the bank proves the first claim without assuming independence of its members. On the joint event, the winning bank point has energy at most $Y\leq b-z$.
\end{proof}

\subsection{The expected value of choosing after the shift}

The tail bound concerns a particular shortfall. The same argument tells us what the privilege of choosing \emph{after} seeing the target is worth on average. Committing to the best old point before the shift gives expected energy $b$. Let $Z_i=\langle r(x_i),\delta\rangle$. For each $t>0$,
\begin{align*}
 0\leq b-\E\min_i E_q(x_i)
 &\leq \E\max_i Z_i\\
 &\leq t^{-1}\log\sum_i \E e^{t Z_i}
 \leq \frac{\log k}{t}+2ta^2U .
\end{align*}
The first inequality follows because the reader could always keep the old choice. The next uses the nonnegative excess training energy of each alternative over that choice. Jensen's inequality and the preceding moment bound give the last two steps. Minimizing over $t$, or taking a limit for $k=1$, gives
\begin{equation}
 0\leq b-\E\min_i E_q(x_i)\leq a\sqrt{8U\log k}.
 \label{eq:bankvalue}
\end{equation}
This is a ceiling on the value of selection among unchanged points. If $a$ is fixed and positive, $U=O(m)$ and $\log k=o(m)$, that value is sublinear in the number of edges. The expected penalty $h/2$ paid by any one fixed point grows linearly. A large collection of old answers can therefore leave most of the cost of an independent target change intact. The calculation says nothing about how much of that cost a fresh search can recover.

The geometry matters even for a bank of two. Suppose the two training energies are equal and put $v=r(x_1)-r(x_2)$. Using $\max(s,t)=(s+t+|s-t|)/2$, the expected benefit of choosing between them is exactly $\tfrac12\E|\langle v,\delta\rangle|$. Write $\bar v$ for the average entry of $v$. For $m\geq2$, exchangeability and the zero sum of the shift imply
\[
 \E\langle v,\delta\rangle^2
   =\frac{h}{m-1}\|v-\bar v\mathbf 1\|^2 .
\]
Indeed, the diagonal second moments are $h/m$ and each row of the covariance matrix sums to zero. Thus configurations that differ by a rigid motion offer the very same option, and even a uniform difference in residuals contributes nothing to selection under balanced shifts. A bank built to cover future targets should distinguish the directions along which its answers err. The number of coordinate arrays is a poor measure of that diversity.

\subsection{How the bound bears on the observed margins}

Across both fixed-call procedures the largest stored training energy was below 1,620. At $U=1700$, $a=.2$ and $k=4$, (\ref{eq:bankvalue}) places the expected benefit of waiting to choose below 27.47 energy units. This comparison uses the best training point as its reference. For competition with the fresh proposal we instead use the joint tail. Taking $U=1700$, $k=4$, $a=.2$ and $z=80$ gives an upper bound of $3.11\times10^{-5}$ per new balanced assignment. For the archived first-pass energies the smallest observed $b-Y$ was 97.11 for fixed lengths and 85.39 for learned lengths (Figure~\ref{fig:shift}). We chose the illustrative margin after examining the records. The calculation is neither a significance test nor a conditional probability given the observed margin. To bound the chance of a future bank win one must also control $\Pr\{b-Y<z\}$.

The asymmetry in the proof is physical. A stored point's residual vector is fixed before the target is known. The fresh solver can turn its residuals toward the realized target. Refining stored points under the new target before comparing them also escapes this bound. But refinement competes with the fresh proposal for time.

A separate timed control shows just how costly that competition can be. It divided the search allowance among four stored points and used a common perturbation across slots. On the unit target it beat the fixed procedure on 101 of 114 graphs, with a mean gain of $0.3111\%$. Under shifted targets it lost on every graph, with a mean gain of $-1.6339\%$. This control also trained with a different perturbation scale ($.16$ instead of $.08$). The reversal leaves two plausible explanations. Old coordinates may be poor starting points, or splitting a short search four ways may leave too little time for any one trajectory to adjust.
\FloatBarrier
\section{When every present decision agrees}
\label{sec:revision}

A common incumbent can make two search histories look identical at the output. What if agreement persists for every decision the reader currently faces? A source withdrawal shows why even that stronger test can fail.

\subsection{A model with known source identities}

Let the hidden state $M$ be one of the 15 perfect matchings of six named vertices, with a uniform prior. A matching pairs the vertices into three disjoint edges. A report asserts or denies that a particular edge belongs to $M$. Its source has an identifier and a version. The latest version replaces any earlier statement from that source. A withdrawal leaves it with no active contribution. Identical copies of a version count once. We exclude conflicting reports with the same identifier and version.

The distinction between an assertion and its support is central to truth maintenance \cite{doyle1979truth}. Incremental view maintenance asks how to update a query result after changes to the underlying relations \cite{gupta1993views}. Provenance semirings retain algebraic information about which inputs contributed to a result \cite{green2007provenance}. The distinction is concrete here. To add a report a reader can often work with a running sum. To replace a report it must also know what to subtract. Dong, Berti-Équille and Srivastava use source histories to study copying when dependence itself must be inferred \cite{dong}. We supply the attribution, so that mistakes in using it can be separated from mistakes in discovering it.

Assume that distinct active sources are conditionally independent with symmetric accuracy $.8$. Let $c_e$ be the sum of active signs on edge $e$, using $+1$ for assertion and $-1$ for denial. A positive report multiplies the odds that its edge is present by four. A negative one divides them by four. The resulting posterior is
\begin{equation}
 p_c(m)=\frac{4^{\sum_{e\in m}c_e}}{\sum_{m'}4^{\sum_{e\in m'}c_e}}.
 \label{eq:posterior}
\end{equation}
Subtracting the minimum exponent before exponentiation yields integer weights. To update them, subtract the old signed contribution when a newer version arrives, then add the new one. Skipping older or duplicate versions preserves the invariant that each count equals the sum over the latest active reports. Theorem~\ref{math:revision-thm} proves agreement with full replay by induction on arrivals.

\subsection{What the utilities reveal}

An action $A$ selects three vertices. The reader earns three units for each matched edge cut by $A$, plus externally supplied vertex rewards $h_v$ on the selected side. Write $p_e=\Pr_c(e\in M)$ and let $\partial A$ be the edges with exactly one endpoint in $A$. The expected reward is
\begin{equation}
 u_c(A,h)=3\sum_{e\in\partial A}p_e+\sum_{v\in A}h_v .
 \label{eq:utility}
\end{equation}
Edge marginals suffice for choosing among all 20 actions under any $h$. The converse is more revealing.

\begin{proposition}[Present utilities and a future withdrawal]\label{prop:withdrawal}
Under (\ref{eq:posterior}), the table of all twenty expected rewards for any one known $h$ determines the entire posterior over matchings. Even the complete table for every $h$ can fail to determine the posterior after a specified source withdraws.
\end{proposition}
\begin{proof}
Remove the known vertex rewards and divide by three to obtain the expected cut size $C(A)$. For a triple, each internal matched edge reduces the cut size by two from a maximum of three. Fix a pair $u,v$. The expected internal-edge count summed across the four triples containing that pair is
\[
 4p_{uv}+\sum_{w\ne u,v}(p_{uw}+p_{vw})=2+2p_{uv},
\]
since each vertex has exactly one partner. Hence
$\sum_{A\supset\{u,v\},\,|A|=3} C(A)=8-4p_{uv}$.
This recovers every edge marginal.

To see why the marginals determine the distribution within the model, compare two count vectors $c,c'$. Substituting (\ref{eq:posterior}) into the sum of the two directed Kullback--Leibler divergences cancels the normalizing constants and gives
\[
 D(p_c\Vert p_{c'})+D(p_{c'}\Vert p_c)
 =(\log 4)\sum_e(c_e-c'_e)(p_e-p'_e).
\]
Equal marginals make both terms zero, so the distributions coincide. This is the mean-parameter property of an exponential family \cite{wainwright}. Uniqueness of $c$ is unnecessary.

Finally let sources $a$ and $b$ give opposite reports about one edge, with no other reports. Interchanging the sources preserves every count and hence every current utility. Withdraw $a$. The prior odds of the edge are $1:4$. A remaining positive report gives posterior probability $1/2$, and a remaining negative report gives $1/17$. The same utility table must therefore support two incompatible answers to the same withdrawal request.
\end{proof}

This argument allows an unusually generous definition of present agreement. The reader sees the value of every action, including those it would never choose. Recovering the posterior from its marginals uses the model family and can fail for arbitrary distributions on matchings. The loss of source attribution arises even inside that family.

\subsection{A different decision after the same correction}

A difference between probabilities need never change the action a reader would take. Here it does. Call the disputed edge $uv$, choose a third vertex $w$, and give $u,v,w$ one unit of reward each, with zero for the other vertices. Before withdrawal the matching is uniform. All triples have equal expected cut size, so $\{u,v,w\}$ is the unique best action under both histories.

Write $p$ for the probability of $uv$ after a report is removed. The remaining evidence concerns only that edge. Conditional on whether $uv$ belongs to the matching, all compatible matchings are equally likely. Compare a triple separating $u$ from $v$ with one keeping them together. When the edge is present, separation cuts it and cuts an average of $4/3$ edges on the other four vertices. Keeping the pair together cuts exactly one edge. When the edge is absent, the respective averages are $5/3$ and $2$. One way to obtain the latter figures is to start from the unconditional uniform cut expectation $9/5$ and subtract the contribution from the event $uv\in M$, whose probability is $1/5$.

The best separating triple sacrifices one unit of vertex reward. From (\ref{eq:utility}), its advantage over the best triple keeping the pair together is therefore
\[
 3\left[p\left(\tfrac73-1\right)+(1-p)\left(\tfrac53-2\right)\right]-1=5p-2 .
\]
A positive report left in force gives an advantage of $1/2$. A negative one gives $-29/17$. The optimal action sets after withdrawal are disjoint. This loss of a decision occurs even though there was no ambiguity about the best decision before withdrawal.

A reader that has forgotten the assignment can hedge. Let $z$ be its probability of separating the pair. Choosing the most rewarding action within each class is possible without knowing the sign, so the smallest achievable worst-case loss in posterior expected reward is
\[
 \min_{0\leq z\leq1}\max\left\{\tfrac12(1-z),\,\tfrac{29}{17}z\right\}
 =\frac{29}{75}.
\]
The two losses agree at $z=17/75$. A single bit recording which witness affirmed the edge removes this entire loss. This is a minimax comparison between two specified histories. The realized regret against a known matching in the simulation below is a different quantity.

\subsection{What a withdrawal request supplies}

At first sight this difficulty seems to contradict the familiar rule for reversing a Bayesian update. Nguyen, Low and Jaillet start their treatment of Bayesian unlearning with the exact deletion identity before considering approximate inference \cite[Eq.~2]{nguyen}. When a strictly positive likelihood factors over observations and the deleted contribution $L_j$ is available, the revised posterior is
\[
 p_{-j}(m)=\frac{p(m)/L_j(m)}{\sum_{m'}p(m')/L_j(m')}.
\]
There is no difficulty performing this operation in our example. The difficulty is knowing which of two factors belongs to the name on the request.

More generally, consider any two such histories with the same strictly positive posterior. Their revised posteriors agree for a given name precisely when the two likelihood factors attached to that name are proportional as functions of $m$. Sufficiency follows by normalization. Necessity follows by canceling $p(m)$ in the two expressions for $p_{-j}(m)$. This identifies what attribution has to preserve. Two differently worded records can be interchangeable for revision if their likelihood ratios agree, while two records that cancel in today's posterior can require separate treatment tomorrow.

The location of this information is a design choice. Quass and colleagues ask which auxiliary views let a database maintain a result using only the supplied changes \cite{quass}. Here a map from names to active contributions performs that function, with version numbers to prevent old reports from returning after withdrawal. Ghazi and colleagues allow information to travel back with a removed example in a ticketed learning scheme \cite{ghazi}. That approach changes the communication available at deletion. Our next bound assumes the reader receives a name alone. It concerns exact posterior revision under that restriction and gives no general lower bound for machine unlearning.

\subsection{How many distinctions can one posterior hide?}

Fix $n$ named sources reporting on a single proposition. Exactly $k$ reports are positive. With finite prior odds $O_0>0$ and symmetric likelihood ratio $r>1$, all assignments give the same odds $O_*=O_0r^{2k-n}$. Deleting source $j$ gives $O_*r^{-s_j}$, where $s_j$ is its sign. Any two different assignments disagree at some $j$. The deletion responses then differ, so a deterministic reader with no external access needs at least $\binom nk$ states to handle every request. Enumerating the positive subsets attains this count if decoding time is unrestricted. The exact fixed-width cost is $\lceil\log_2\binom nk\rceil$ bits, assuming $n,k,r,O_0$ and the order of the names are public.

Appendix~\ref{math:continuation} derives this count from a general criterion for distinguishing histories. The bound concerns what a reader can do \emph{on its own}. If the deletion request includes the old sign, one division suffices from the common odds. If an archive can supply that sign, local storage can be exchanged for a read. A claim about how much a system must remember has to specify what information arrives with the next operation.

\subsection{What fails in a finite decision task}

We generated 128 worlds for each of three conditions. Each begins with twelve reports and then receives four additional reports. In the duplication and withdrawal conditions, eight copies of a deliberately selected false positive arrive. In the withdrawal condition the source is subsequently withdrawn. At each of three checkpoints the reader chooses an action for each of six reward vectors drawn uniformly from $\{-2,-1,0,1,2\}^6$ excluding the four contexts used to construct the restricted action set, resolving ties lexicographically. The latent matching stays fixed. The generator uses ground truth to select the false source, so (\ref{eq:posterior}) does not condition on the full mechanism generating these adversarial histories. Agreement with replay tests correct maintenance of the specified rule. We score accuracy separately against the true matching.

\begin{table}[htbp]
\centering\small
\caption{Final decisions in the 384-world development simulation. Regret is the difference between the best reward under the true matching and the reward earned. Log loss uses the probability assigned to the true matching. The last column gives the proportion of decisions differing from replay.}
\begin{tabular}{llrrr}
\toprule
History & Reader & Regret & Log loss & Disagreement\\\midrule
Clean & Replay or incremental &1.048&1.179&0\\
 & Count every copy &1.048&1.179&0\\
 & Frozen after training &1.288&1.410&.276\\
 & Restricted actions &1.652&1.179&.456\\\midrule
Duplicate & Replay or incremental &1.094&1.159&0\\
 & Count every copy &3.115&8.221&.604\\
 & Frozen after training &1.329&1.333&.350\\
 & Restricted actions &1.793&1.159&.543\\\midrule
Withdrawal & Replay or incremental &.796&1.072&0\\
 & Count every copy &2.781&8.374&.661\\
 & Frozen after training &1.103&1.381&.270\\
 & Restricted actions &1.624&1.072&.509\\
\bottomrule
\end{tabular}
\end{table}

The reader that counts every copy ignores withdrawals. It agrees with replay on clean histories. After withdrawal its mean regret exceeded replay by 1.986 units (descriptive paired 95\% interval $[1.662,2.309]$ across worlds). An entirely different failure occurs when a reader retains at most four previously optimal actions and reranks only those actions with current replay probabilities. Its log loss must agree with replay by construction. Its regret nevertheless more than doubled after withdrawal. A reader may know the relevant probabilities and still have discarded the best available response.

Here the connection with the spring experiment is exact at the level of the choice rule. If $V(a)$ is the current expected reward of action $a$ and $B$ is a nonempty bank, then $\max_{a\in B}V(a)\leq\max_a V(a)$. Restricting the choice to $B$ loses nothing precisely when the bank contains a current maximizer. In the spring experiment the bank instead enlarges a candidate set by competing with a fresh proposal. The best score available at that moment cannot get worse. In either setting the guarantee ends at that choice. A later perturbation may spoil a promising point, and a better expected action may be worse on a particular realized matching.

Replay and incremental maintenance agreed throughout. A second likelihood calculation in the same research pipeline matched all 2,304 posterior and 13,824 action comparisons. In the withdrawal condition incremental maintenance visited 25 incoming records across checkpoints, against 61 logical visits for replay. It also carried about 287 bytes of serialized state against two bytes for replay, excluding the common ledger. These representation-specific counts establish no general speed advantage.

\subsection{What changes when the reader chooses a citation?}

An exploratory text experiment illustrates the difference between preserving an answer and preserving its justification. We presented a fixed language model (Qwen2.5-1.5B-Instruct) with an original record, a subsequent notice and constructed retellings. The reader had to choose one binary answer and one document identifier. Each input was limited to 512 tokens. A filter received correct dependence flags and suppressed the retellings. The resulting prompts were identical to those without copies. This intervention measures the effect of supplying clean input to a particular reader. It cannot measure the reader's ability to discover copying.

On 40 synthetic families with dependent retellings, correct final decisions rose from 15 to 33. Net changes across five template groups were $+5,+8,+2,+5,-2$. Sixteen additional histories used paraphrased articles and notices selected for changes in status. The filtered reader answered eleven correctly against nine for replay. Exchanging two identifiers gave nine for each. Within the filtered condition the exchange changed two answers and twelve physical document selections. In full replay, moving the notice to the end changed fourteen document selections and no answers.

The distinction between identifier and position effects is familiar from studies of multiple-choice selection \cite{wei}. Here it bears on a different inference. A stable answer under reordering can coexist with highly unstable attribution. Wallat and colleagues distinguish whether a document supports a generated statement from whether the model relied on that document in producing it \cite{wallat}. Our identifier swap examines an earlier step. With the text held fixed, can the reader even point reliably to the same physical record? A failure at that step makes a citation risky to use as an address for subsequent correction. A success would still leave both entailment and causal reliance to be established.

The histories are a small, deliberately constructed set, the scoring keys lack independent human adjudication and a selected citation need not entail an answer. The observed changes in selection are directly measurable even where the correct substantive answer is disputed.
\FloatBarrier
\addtocontents{toc}{\protect\clearpage\protect\section*{Contents \protect\hfill\protect\normalfont\protect\small continued}}
\section{Repeated reports with unknown reliability}
\label{sec:reliability}
A verbatim copy adds no independent observation. Repeated judgments by the same person pose a different problem. Each judgment can supply fresh evidence while sharing a common, uncertain source of error. Dawid and Skene estimate observer error rates from imperfect judgments \cite{dawid}. Li, Rubinstein and Cohn study correlations between workers \cite{licorr}. We isolate dependence \emph{within} one source by giving the reader the correct prior over source types. This lets us measure precisely what is lost by replacing an uncertain accuracy with its mean.

Suppose a reader receives two identical sets of eight answers. In one history they worked independently. In a second, one copied the other. In a third, a single person answered twice on separate occasions, making fresh errors at a characteristic rate. The visible words may agree in all three histories. Counting every answer as a separate vote gives too much weight to the copy. Suppressing every repeated judgment loses real information in the third history. The identity of a source is useful partly because it tells a reader which uncertainty is shared across observations.

\subsection{Design and exact likelihood}
Use the same 15 matchings, 20 actions, uniform prior on matchings and six utility contexts drawn independently with coordinates uniform on $\{-2,-1,0,1,2\}$ excluding the four training contexts. Each of two identified sources independently draws its accuracy $\theta$ once, taking value .8 with probability $p$ and .2 otherwise. Given truth and the two accuracies, each source reports on eight independently sampled uniform edges with replacement. A report is correct with probability $\theta$. Calibration exposes the correctness indicators of $k$ additional responses to known questions per source. We vary $p$ over $.25,.50,.75$ with 512 independent synthetic worlds per value. Within each world $k=0,2,8$ uses nested prefixes of the same calibration draws, with targets and contexts held fixed. This yields 1,536 worlds, not 4,608 independent replicates. This experiment contains no tombstone or copying operation.

For one source with $a$ correct responses in calibration, put $u=p4^a$ and $v=(1-p)4^{k-a}$. The posterior mean accuracy is $\bar\theta=(4u+v)/(5(u+v))$. If a proposed matching agrees with $h$ of the eight target reports, the two likelihoods are
\begin{align*}
 L_{\mathrm{plug}} & = \bar\theta^h(1-\bar\theta)^{8-h},\\
 L_{\mathrm{mix}} & = \frac{u4^h+v4^{8-h}}{(u+v)5^8}.
\end{align*}
Multiply across sources and normalize over matchings. The mixture integrates one latent accuracy per source. The plug-in product uses the single-report predictive probability repeatedly. At $p=.5,k=0$ the latter gives equal likelihood to every matching. The mixture can still distinguish consistency patterns across reports. This is a consequence of the supplied likelihood, not learned source discovery.

\subsection{Information that no single report carries}

Consider $p=1/2$ and $k=0$. Conditional on either truth value of an edge, a single answer is a fair bit. Yet the correctness indicators of two draws from the same source have covariance $\operatorname{Var}(\theta)=.09$. For example, the probability that both are correct is $(.8^2+.2^2)/2=.34$ rather than $.25$. The two observations share a source type even when they concern different edges. Taking an average accuracy before multiplying likelihoods destroys precisely this dependence.

To see how this tells us something about the matching, take two distinct questions. If the true answers coincide, the two observed answers agree with probability $.34+.34=.68$. If the true answers differ, they agree with probability $.32$. Observed agreement thus favors a matching that gives the same truth value to both questions by a likelihood ratio of $17/8$. Which of the two statements is true may remain obscure. Their relation is already informative. A reader can exploit that relation even if it never decides whether to trust the speaker.

There is an information-theoretic interpretation. Let $H$ be the reports, $Q$ the questions and $S=f(H,Q)$ a summary available to a reader with predictive law $R$. For positive predictive probabilities, the excess expected log loss over the exact reader is
\begin{align}
 \E\log\frac{\Pr(M\mid H,Q)}{R(M\mid S,Q)}
 &= I(M;H\mid S,Q) \notag\\
 &\quad+\E D\big(\Pr(M\mid S,Q)\Vert R(\cdot\mid S,Q)\big).
 \label{eq:info}
\end{align}
Insert $\Pr(M\mid S,Q)$ into the ratio and take conditional expectations. The first term measures information missing from the summary. The second measures the penalty for interpreting the retained information incorrectly. This use of the logarithmic score relies on its strict propriety \cite{gneiting}.

In the symmetric uncalibrated case, the plug-in reader always predicts the uniform prior. It is therefore equivalent in prediction to a reader that discards all the answers. The exact mixture's expected advantage over it is $I(M;H\mid Q)$, since questions are independent of the matching. Under this specific generating law the observed difference of 1.206 nats estimates information in the joint answers even though each answer alone supplies zero. Calling the same difference a loss of stored information would require evidence that the reports had actually been discarded.

\subsection{Calibration and decision quality}
Fixed .8, uniform and oracle-accuracy readers provide controls. Only the oracle sees realized accuracy. Integer weights for the mixture matched a second calculation enumerating all four latent source-type pairs for 69,120 world, calibration and matching combinations. We score the negative natural logarithm of the probability of the true matching, the mean squared error of the fifteen edge probabilities (edge Brier score), and regret averaged over the six decisions.

\begin{table}[htbp]
\centering\small
\caption{Mixture minus plug-in mean loss. Lower favors integration. Brackets give descriptive paired world-level 95\% intervals for log loss, with $1.96$ standard errors. All three calibration settings reuse the same targets within each prior.}
\begin{tabular}{rrrrr}
\toprule
$p$ & $k$ & Log loss [interval] & Edge Brier & Regret\\\midrule
0.25 & 0 & -0.957 [-1.093, -0.821] & -0.0398 & -0.919\\
0.25 & 2 & -0.436 [-0.542, -0.330] & -0.0175 & -0.357\\
0.25 & 8 & -0.076 [-0.119, -0.034] & -0.0039 & -0.061\\
0.5 & 0 & -1.206 [-1.310, -1.102] & -0.0562 & -1.507\\
0.5 & 2 & -0.468 [-0.560, -0.376] & -0.0209 & -0.454\\
0.5 & 8 & -0.092 [-0.142, -0.041] & -0.0032 & -0.064\\
0.75 & 0 & -0.934 [-1.064, -0.804] & -0.0381 & -0.899\\
0.75 & 2 & -0.472 [-0.572, -0.372] & -0.0195 & -0.438\\
0.75 & 8 & -0.073 [-0.117, -0.028] & -0.0026 & -0.098\\
\bottomrule
\end{tabular}
\end{table}

All nine observed mean log-loss differences favor integration under the generating law. At $p=.5$ the plug-in and mixture log losses are 2.708 and 1.502 without calibration, falling to 1.284 and 1.193 with eight calibration responses. The oracle gives 1.141. The result concerns a known two-point family with a known prior. Retaining source-level information helps here because it permits the correct joint likelihood. The declining advantage of integration as calibration grows has a simple explanation. As the posterior on accuracy concentrates on one type, the product of predictive means approaches the mixture of products. The two rules agree exactly if the type is known. The opportunity to use dependence is greatest here when the prior affords the least guidance about how to interpret an isolated report.

\subsection{When yesterday's calibration is misleading}
We revisited the 512 worlds at $p=.5$ after seeing the primary results. First, reverse every target response while leaving calibration, queried edges, contexts and latent matchings unchanged. Conditional accuracy becomes $1-\theta$. Second, replace target responses by independent fair signs, removing all target information. Readers remain unchanged.

\begin{table}[htbp]
\centering\small
\caption{Mean matching log loss in exploratory stresses. The uniform reader gives $\log(15)=2.708$ throughout. The two stresses are transformations of the original worlds.}
\begin{tabular}{lrrrr}
\toprule
&\multicolumn{2}{c}{$k=0$}&\multicolumn{2}{c}{$k=8$}\\
Regime & Plug-in & Mixture & Plug-in & Mixture\\\midrule
Stable reliability &2.708&1.502&1.284&1.193\\
Reversed accuracy &2.708&1.502&8.856&6.321\\
Independent fair signs &2.708&3.569&4.396&4.265\\\bottomrule
\end{tabular}
\end{table}
The unchanged loss under reversal at $p=.5,k=0$ has an exact explanation. Reversing answers exchanges $h$ and $8-h$, which simply exchanges the two equally weighted terms in the mixture. Calibration breaks that symmetry. At $k=8$, old calibration can supply strong evidence for precisely the wrong orientation. At eight calibration responses, mean regret increased from 1.029 to 4.537 for the mixture, versus 2.915 for uniform. Under fair signs the presumed dependence is itself harmful. If responses really are independent fair signs, the uniform prior is the exact posterior. Any reader that moves away from it then pays a positive expected divergence penalty. The failure comes from imposing dependence on a source that no longer has it.
This reversal also changes the interpretation of a calibration record. Eight correct responses can provide excellent evidence about the source at the time those responses were made. Their bearing on a later report depends on how enduring that competence is. A reader needs a theory of what can change between the two occasions. The next experiment gives it such a theory and asks which features of the incoming reports actually sustain the improvement.
\FloatBarrier
\section{Detecting changes without target labels}
\label{sec:tracking}

\subsection{Which observations identify source reliability?}
How much history should a reader trust when the source itself can change? D\"onmez, Carbonell and Schneider estimate annotator accuracy over time and consider whom to query \cite{donmez2010}. Mazzetto and colleagues adapt the amount of recent evidence used to estimate weak sources, trading the variance of a short sample against bias from older observations \cite{mazzetto}. We hold the supply of reports fixed. A comparison between a transition model and a short window can then reveal when a model of persistence helps and when it slows the response.

The problem has two sources of temporal structure that are easy to confound. A new matching is generated every round, so even a perfectly remembered matching is of no help in predicting the next one. The sources persist. The information worth carrying between rounds concerns how to read those sources when they describe an entirely new object. This separation lets us remove detail from the history used for learning reliability while leaving the evidence for the current decision intact.

On each of 2,048 independent paths the two sources independently draw their accuracies from $.2$ and $.8$ with equal probabilities. We supply eight initial calibration judgments per source and generate 24 fresh uniform matchings. At each round each source answers eight independently sampled edge questions with replacement. There is no feedback about target correctness. Each path is evaluated in five coupled regimes. The first eight rounds are stable. At round nine we leave accuracies unchanged, reverse both, interpolate linearly to the reversed values over eight steps, reverse only the first, or set both to $1/2$. The reader sees neither the regime nor the change time. The five regimes share latent matchings and random draws within a path. Only paths are independent replicates.

Let $s=(s_1,s_2)\in\{.2,.5,.8\}^2$ be a pair of candidate accuracies. Calibration initializes a two-point posterior independently for each source. Before every target, each type stays fixed with probability .97 and moves to each alternative with probability .015. The product transition matrix is $K$. For incoming state probabilities $q$ and $h_i(m)$ agreements with candidate matching $m$, form
\[
 J(s,m)=\frac{(qK)_s}{15}\prod_{i=1}^2s_i^{h_i(m)}(1-s_i)^{8-h_i(m)}.
\]
Normalize the full table, sum over types to predict the matching and over matchings to carry type probabilities forward. The persistent state has nine components. The main control updates with $K=I$, which initially excludes the neutral type. A frozen reader uses only its initial calibration to weight the types. A window reader starts with a uniform prior on type pairs and uses the current round and up to two preceding rounds.

\subsection{Prospective comparisons}
We recorded local hashes of the protocol and code before simulation. For each regime we compare the within-path mean matching log loss in rounds 9--24. The family comprises four tests against zero for changing sources and a stability tolerance of .08 nats, set as a planning choice. With 2,047 degrees of freedom, we use the .99 Student quantile times the paired standard error for each upper bound. This gives approximate familywise coverage of at least .95 by Bonferroni. All four upper bounds for change fell below zero. The upper bound for stability remained below the specified tolerance.

\begin{table}[htbp]
\centering\small
\caption{Mean log loss after round eight. Static learns with a constant latent type. Window uses the last three rounds. The final columns compare adaptive to static. Lower loss is better.}
\begin{tabular}{lrrrrrr}
\toprule
Regime & Adaptive & Static & Frozen & Window & Difference & Upper 99\%\\\midrule
Stable &1.209&1.168&1.204&1.303&$+.040$&$+.044$\\
Both reverse &1.444&5.965&6.338&1.489&$-4.521$&$-4.445$\\
Gradual &2.016&6.777&5.428&1.903&$-4.761$&$-4.707$\\
One reverses &1.305&3.134&3.340&1.397&$-1.828$&$-1.787$\\
Fair signs &3.060&4.634&4.372&3.074&$-1.573$&$-1.543$\\\bottomrule
\end{tabular}
\end{table}

The static control wins during stability. A three-round window wins against the main adaptive reader during gradual reversal. When both sources give fair signs, uniform prediction wins with loss $\log(15)=2.708$. Under full reversal the adaptive reader reduces mean regret from 3.519 to 1.298 and mean edge Brier score from .210 to .096 relative to static updating. It increases regret during stability from .991 to 1.025.

The comparison with a short window is especially informative. During gradual reversal the imposed sequence passes through accuracies for which neither extreme type is a close fit. A short window forgets past evidence on a fixed schedule, while the transition model can assign a long history of consistent evidence to a persistent type. Both are responses to the difficulty of choosing how far back to look \cite{mazzetto}. The experiment shows the cost of that choice. It cannot isolate the contribution of the transition rate from the contribution of the available types.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/tracking.pdf}
\caption{Each point averages 2,048 paths. The shaded period starts at the hidden intervention. Learning can take several rounds. Dashed gray denotes uniform prediction.}
\end{figure}

\subsection{Delay and diagnostic limits}
Freeze the most probable type of each source after round four. A diagnostic flag occurs whenever that type's marginal posterior falls to .05 or below. Flags have no effect on predictions. Under abrupt reversal 133 of 2,048 paths flagged at least one affected source in the first round. Within four rounds this increased to 2,002 (97.75\%, descriptive Wilson interval 97.02--98.31\%). Over the 16 stable evaluation rounds 64 paths flagged at least once (3.13\%, 2.45--3.97\%). These windows differ. A flag identifies a departure from an estimated reference and can also correct an initial misclassification. Mean log loss under abrupt reversal was 3.545 at onset and 1.993 in the next round.

\subsection{How far can a reader get by counting positive answers?}

The adaptive reader has two advantages over a static binary reader. It can move probability between types, and it can represent a neutral source. Giving a static reader the same initial support as the adaptive reader lowered full-reversal loss from 5.965 to 4.386. Allowing transitions between just the two extreme types lowered loss further to 1.380, better than 1.444 for the three-type model. The reverse trade-off appeared under independent fair signs, where the two-type model scored 3.843 against 3.060. A state that seems redundant when a source simply reverses can matter when it ceases to be informative.

The more revealing control discards the edge identities after each round. Let $\pi$ be the probability that a uniformly asked question has a positive answer. The chance of a positive report from a source of accuracy $\theta$ is
\[
 p_+(\theta,\pi)=(1-\theta)+(2\theta-1)\pi.
\]
Every matching has exactly three positive edges among fifteen. Conditional on a source type and any fixed matching, eight independent questions drawn with replacement yield a positive count with law $\operatorname{Bin}(8,.8-.6\theta)$. A reliable source says yes with probability $.32$, and its reversed counterpart with probability $.68$. Because this conditional distribution is the same for every matching, the count informs us about the source. Once we average over question identities, the count alone carries no information about which matching was drawn.

With equally likely extreme types and no calibration, let $B\sim\operatorname{Bin}(8,.32)$. The likelihood ratio crosses one at four positive answers. A reader using just one count therefore distinguishes the two types with error
\[
 \Pr(B>4)+\tfrac12\Pr(B=4)=0.15343.
\]
This is a property of the observation model. The sequential reader carries a different prior at each round.

There is a further simplification. Conditional on the types and the matching, the two counts are independent. Neither count likelihood depends on which matching occurred, so averaging over a common matching preserves their independence given the types. The initial calibration and the transitions factor across sources as well. By induction the posterior based on count histories factors into two distributions on three types. Four free probabilities suffice for this update, although the implementation uses the common nine-entry array. For the full reports, summing over a common unknown matching can couple the sources.

We used every report and its edge identity to infer the current matching. In parallel, we updated a separate distribution on source types from the two counts alone. Only this latter distribution passed to the next round. After abrupt reversal this reader scored 1.476 nats, only 0.032 above the full filter. Across all five regimes the gap ranged from 0.011 to 0.052 nats. These comparisons are exploratory. Appendix~\ref{app:repeat} reports the checks on the original seeds. Their difference need not equal the information term in (\ref{eq:info}).

The calculation also exposes a weakness of this benchmark. A reader may appear to discover that a witness became unreliable when all it has detected is a change in the rate of positive statements. If prevalence is unknown, $(\pi,\theta)$ and $(1-\pi,1-\theta)$ have the same positive rate. If $\pi=1/2$, the count carries no polarity information. Full structured reports may still contain other clues.

\subsection{What remains when positive counts are uninformative}

Jaffe, Nadler and Kluger use second and third moments of the outputs of multiple classifiers to estimate accuracies without labels under conditional independence assumptions \cite{jaffe}. The source of structure in our setting can be quite different. Several questions addressed to a single speaker can stand in a known relation to one another. That relation can orient the speaker's answers even if each question separately has a balanced truth value.

Consider a separate finite example. Choose one of four vertices uniformly and keep its identity hidden. Sample edges of the complete graph independently and uniformly with replacement. Each question asks whether its edge touches the hidden vertex. Exactly three of the six edges touch it. A source answers independently with accuracy $\theta$ conditional on the questions and vertex. With question identities discarded, the number of positive answers in $n$ draws is $\operatorname{Bin}(n,1/2)$ at every accuracy. A long record of these counts is as uninformative about polarity as a short one.

Now retain the identities of the edges and consider three draws forming a triangle. The hidden vertex either lies outside the triangle or belongs to it. Consequently the number of true positive answers is always zero or two. Each mistaken answer flips the parity of this number. The chance of observing an even number of positives on that triangle is
\[
 \Pr(\mathrm{even}\mid\mathrm{triangle},\theta)
 =\theta^3+3\theta(1-\theta)^2
 =\tfrac12\{1+(2\theta-1)^3\}.
\]
It is $.608$ for a reliable source and $.392$ for its reversed counterpart. Once the reader has identified a triangle, it can record its parity and discard the individual labels. The relevant distinction is which three answers belong together at the time of the calculation. This example gives a testable distinction for a balanced experiment. A reader exploiting question structure can use triangle parity. A reader learning solely from the overall frequency of positive reports cannot. These probabilities are consequences of the construction, separate from the simulated results on six vertices.

\paragraph{A case with no identification.}
Suppose a hidden independent fair bit each round optionally reverses all signs from both sources together. Conditional on the matching and questions the resulting likelihood averages the raw sign likelihood and its global complement. Simultaneously replacing the two accuracies by their complements exchanges the two terms. With identical initial calibration and pre-change law, the masked observation streams therefore have identical distributions under stability and full reversal. Every observation-based flag has the same probability under both over any fixed window. Complementing the mask along with the reversed signs produced byte-identical streams in the control. This impossibility statement requires the shared fair mask. It does not follow merely from having balanced labels.
The examples distinguish three situations that call for different tests of tracking. A reader may detect changes in a base rate, it may detect violations of known relations among answers, or it may be given a stream whose symmetries make change undetectable. The low loss of the count reader in our simulation is evidence for the first route. The triangle supplies a setting in which only the second of those routes can help. The shared mask removes the distinction between stability and complete reversal even for a reader with unlimited storage.
\FloatBarrier
\section{When a price fails to enforce a retrieval limit}
\label{sec:prices}

So far a reader asked to withdraw a source either had the relevant sign or lacked it. An archive introduces a third possibility (Appendix~\ref{math:probes}). The information is present but the reader must find it within a limited number of reads. We examine this case because a standard way of assigning value to memory, pricing each operation and choosing the cheapest design, can miss the design a hard limit requires.

\subsection{Two requests to the same index}

Consider an archive of 1,024 named bits, exactly two of which are positive. Retain a four-bit index and leave the archive available for adaptive reads of individual bits. The index is constructed before the request arrives. One request asks for both positive names, with worst-case read cost $T$. The other supplies a certified positive name to be deleted and asks for the survivor, with worst-case cost $D$. The index must serve both requests. The deletion certificate supplies information absent from the general withdrawal problem in Section~\ref{sec:revision}. The two tasks have different lower bounds.

A possible pair is an edge. A message selects a graph of possible edges. Finding the pair within a message is the incidence-search problem of Aigner and Triesch \cite{aigner}. A test asks whether a named vertex belongs to the hidden edge. When a deletion gives one endpoint, only its neighbors need be searched. A list of $d$ possible neighbors takes at most $d-1$ reads, and a run of negative answers shows that this is sharp. Consequently every message graph must have maximum degree at most $d=D+1$.

Follow the negative branch of a full-recovery decision tree. A first positive at read $i$ leaves at most $d$ candidates for the other name and at most $T-i+1$ that can be distinguished in the remaining reads. A wholly negative transcript can identify one final edge. Summing the capacities of the sixteen messages gives the necessary condition
\[
 \binom{1024}{2}\leq16\left(1+\sum_{j=1}^T\min(j,d)\right).
\]
Satisfying the inequality does not itself partition the edges. The constructions and finite verification in Candler \cite{candler} supply that step and determine all 288 budgets $256\leq T\leq543$. We use that result as an input. What follows asks which of those designs a price-based choice would retain.

\subsection{A price can discard the design that meets a hard limit}

Let $D^*(T)$ be the minimum survivor cost at full-read limit $T$. The established finite frontier can be written
\begin{equation}
 D^*(T)=\min\{d\in\{1,\ldots,T\}:d(2T+1-d)\geq65470\}-1 .
 \label{eq:frontier}
\end{equation}
Call a pair supported if it minimizes $T+\lambda D$ for some $\lambda>0$, including a tie. Weighted sums can omit efficient points in discrete optimization \cite{ehrgott,raith}. In two-phase methods the first phase identifies supported points and a further search recovers missing efficient solutions \cite{raith}. The issue here is the consequence of stopping after the first phase and discarding every design that never wins on price.

For $T=306$, the best survivor budget is 137. For $(306,137)$ to beat or tie $(300,142)$, the price must satisfy $\lambda\geq6/5$. For it to beat or tie $(307,136)$ requires $\lambda\leq1$. No price can do both. A library that kept every price-minimizing design would require 142 survivor reads under the limit of 306, a penalty of five reads.

We computed this penalty at every budget. For an efficient pair $(t,d)$ and competitors $(x,y)$, intersect the inequalities $t+\lambda d\leq x+\lambda y$. Competitors with $y>d$ give lower bounds $(t-x)/(y-d)$ and those with $y<d$ give upper bounds $(x-t)/(d-y)$. Removing dominated pairs first leaves 124 candidates. Exact rational comparison yields 29 pairs that win strictly for some price, 55 that can only tie and 40 that never minimize. Across all 288 limits, restricting the library to supported pairs increases the best attainable survivor cost at 58 limits. The largest increase occurs at 306 alone.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/prices.pdf}
\caption{The effect of retaining only designs selected by linear prices. At left, the best achievable cost under a hard limit falls before the next supported design becomes available. At right, the cost of this restriction across all 288 limits. Computed from the frontier in \cite{candler}.}
\label{fig:price}
\end{figure}

\subsection{Remembering a cost and retaining a design}

The missing design illustrates a further distinction between recovering a cost and recovering the object that achieves it. Define
\[
 f(t)=t-\tfrac12-\sqrt{(t+\tfrac12)^2-65470}.
\]
On the interval of interest $f$ is convex since $f''(t)=65470/((t+\tfrac12)^2-65470)^{3/2}>0$. Equation~(\ref{eq:frontier}) gives $D^*(T)=\lceil f(T)\rceil$. Let $L$ join the lower convex hull of the integer cost pairs. On each segment convexity puts $f$ below the chord, so at integer $T$,
\[
 f(T)\leq L(T)\leq D^*(T),\qquad
 \lceil L(T)\rceil=D^*(T).
\]
Thus even the reduced set of supported costs determines the optimal numerical answer after rounding. Interpolating between two budgets does not give a deterministic index meeting the intermediate limit. A planner can predict the right number and still lack the design that realizes it.
At 306 the distinction can be seen without plotting the curve. The chord from $(300,142)$ to $(307,136)$ has height $136+6/7$, whose ceiling is 137. Selecting the latter design six times out of seven and the former once gives those same averages of the two worst-case budgets. On a use of the 307-read design its most demanding input can still exceed the 306-read limit. A guarantee on every input cannot be obtained by averaging the promises of two designs.

The literature on approximating a convex Pareto curve asks how many points one needs to describe it to a given accuracy \cite{chord}. For the particular rounding rule above, exactly 29 tabulated pairs suffice for exact numerical lookup at every integer limit. Keep the endpoints and all strict vertices of the lower hull. The remaining supported points lie on their chords. Conversely, any chord spanning an omitted strict vertex lies strictly above the integer optimum at that vertex, so rounding upward fails there. Both endpoints are required for interpolation over the full interval. This count assumes interpolation through tabulated points. An unrestricted formula such as (\ref{eq:frontier}) need store no such list.

\subsection{Choosing what to keep when one more read is acceptable}

Suppose instead that the planner must retain a library of complete, deterministic index designs. A full-read limit is announced before a new archive is encoded. The planner selects one design, which must then serve either request without redesign. At each strict fall of $D^*(T)$, the library needs a design achieving the new cost at that limit. A design with a smaller full-read cost would have achieved the improvement earlier. Including the first budget gives exactly 124 designs for exact service. This is a count of ready designs, separate from both the number of bits used to describe them and the four bits stored for any one archive.

Herzel and colleagues study approximation with one objective preserved exactly and multiplicative slack on others \cite{herzel}. Here a reader might instead permit one additional survivor read while insisting on the original full-read limit. For an additive allowance of $r$ reads, keep an optimal design at the first uncovered limit $T$. Its survivor cost $D^*(T)$ suffices at all subsequent $t$ until $D^*(T)>D^*(t)+r$. Repeat at the first such $t$. Any competing design feasible at $T$ has survivor cost at least $D^*(T)$ and can therefore cover no longer a stretch from $T$ onward. Replacing that design in an optimal cover and continuing on the remaining suffix proves minimality.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Additional survivor reads allowed & 0 & 1 & 2 & 3 & 4 & 5\\
Minimum number of designs & 124 & 72 & 52 & 40 & 32 & 27\\
\bottomrule
\end{tabular}
\end{center}
A second calculation minimizes over all partitions into consecutive intervals whose first and last optimal costs differ by at most $r$. It gives the same six counts. Thus 72 designs chosen for the hard limit guarantee at most one extra read, while keeping all 84 supported pairs permits a loss of five. In the spring studies we asked which stored answers would ever enter a final search. Here we can answer the corresponding question exactly. A design can be dispensable at every linear price and worth retaining at a particular deadline.
\FloatBarrier
\section{Discussion}

\subsection{What sort of thing has the system learned?}

Two descriptions of the trained spring network are possible. In one, its history has taught it a regularity of the problem. In the other, it has become particularly good at repeating itself. The distinction matters because the same local update can produce either appearance. A configuration that is easily reached early in training will contribute to many rest lengths. Those changes can make it still easier to reach. If the configuration also has low energy under the original lengths, a genuine improvement in the distribution of outcomes can arise without the system acquiring a bias useful outside that history.

The strongest evidence for more than repetition is the comparison with permuted lengths when proposals pass directly to refinement. The correct assignment helps on the original graphs. It carries information that the collection of displacement magnitudes alone lacks. The weak result on shared edges of an independent graph limits the reach of this interpretation. Information about a particular graph can guide search without supplying a rule that travels to another graph. The single-imprint comparison gives the complementary warning. Nearly perfect recurrence accompanied a failure to find a better, geometrically distinct configuration relative to the reference sample.

This reading preserves the point of natural induction \cite{buckley2024natural,watson2025evolution}. A material for which the only durable record is its own deformation has to regenerate a configuration if it is to recover it at all. Changing the probability of regeneration is a substantial achievement under that constraint. A numerical solver can keep the coordinates outside the dynamics. The 631 common selections measure how often that option made the two subsequent computations identical. Using the solver's result to dismiss the material's capacity would grant the material a resource it never had. Using the material's capacity to recommend a solver would overlook a resource the solver already possesses.

\subsection{An intervention on the reader}

The changed-target experiment reverses which trace is visible at the output. The archive is inspected every time, yet exchanging the two banks leaves the answer unchanged. Permuting the displacements changes every answer. A reader interested in the causal influence of a trace and one interested in lowering energy would come away with different assessments of those same interventions. The post-refinement interval permits a small benefit or a small cost. The data leave room for specialized targets on which a displacement is useful and for effects in the tails of the distribution.

One unresolved question is whether retrieval failed because of the order of operations. We would take a single trained bank on each new graph, rescore it, and compare the best old point with a fresh start, giving each the same complete allowance for refinement. A third procedure would return the best old point directly. All would be charged for the same initial scoring, and both searches would use matched perturbations and stopping rules. Within searches that use a learned first pass, we would permute the displacements independently of the choice of starting point. This design separates the value of starting near a previous solution from the value of changing the forces that guide the trajectory.

The direction of the target change offers another discriminating test. The bound in (\ref{eq:bankvalue}) depends on a shift independent of the bank. A recurring task might instead disturb the same subset of edges repeatedly. A solver could accumulate a small number of configurations whose residual differences point along those disturbances. Comparing such tasks with independent shifts of the same norm would test a specific prediction. Concentrating variation along the directions that distinguish stored solutions should increase the value of selecting among them. A repeated change orthogonal to all those differences cannot change their relative scores at all, by (\ref{eq:shiftenergy}).

\subsection{What it means to lose information}

There is a tempting objection to every example in which a reader does worse with a richer record. If the richer record contains the poorer one, access is free and the choice of policy is unrestricted, the reader can imitate the poorer policy. This elementary case of the ordering of experiments \cite{blackwell} is decisive. A harm attributed to memory demands an account of which of those conditions failed. Our four-way refinement spends time that could have gone to one search. The calibrated reader under reversal applies a likelihood based on an obsolete assumption. An accommodated spring exerts a force before the system can decide whether the experience that shaped it is still relevant.

This is also why a revised likelihood can sometimes recover a large apparent loss of memory without storing another bit. In the uncalibrated experiment with equally likely source types, the plug-in reader receives the very reports the mixture reader uses. The plug-in rule gives each hypothetical matching equal probability. The mixture extracts a relation among observations that the first rule discards in calculation. Equation~(\ref{eq:info}) separates the information missing from an available summary from the loss incurred by interpreting it poorly. A performance difference measured in nats cannot tell us which loss we have incurred until we specify what each reader received.

The named withdrawal presents a stronger obstruction. Even a reader with unlimited computation cannot identify the correct factor from the common utility table. Yet the obstruction disappears when the request supplies the factor. In the language of predictive representations \cite{littman,shalizi}, the meaning of a sufficient state changes with the set of future questions. A source name is irrelevant to the matching once its signed contribution has been counted, under the fixed-accuracy model. It becomes relevant to the act of removing that contribution. If a source's accuracy is uncertain, grouping reports by name matters even before a correction arrives. These are two separate reasons for preserving attribution.

\subsection{What makes a retained distinction worth its cost?}

A solver that spends extra effort on training can recover that investment over many uses. A reader required to reverse an update faces a different constraint. We can put a price on saving time across queries. A guarantee must also cover the query on which average savings are irrelevant.

For optional acceleration, let $S\geq0$ be the extra acquisition cost and $d_j$ the saving on use $j$ at matched solution quality, net of retrieval, verification and maintenance. Net savings are $V_n=\sum_{j=1}^n d_j-S$. A constant saving $d>0$ first repays acquisition strictly at $\lfloor S/d\rfloor+1$ uses. For $d\leq0$ the supremum over positive integers is $d-S$. In a changing environment, a positive initial return need not justify indefinite retention. If $d_j=d_0\rho^{j-1}-c$, with $d_0\geq0$, $0\leq\rho<1$ and $c>0$, then
\[
 V_n=d_0(1-\rho^n)/(1-\rho)-nc-S .
\]
The first term is bounded. Some profitable horizons can therefore be followed by a permanent deficit. The formula is a conditional calculation. The spring measurements do not identify a geometric depreciation law.

An exploratory six-graph sparse study (Appendix~\ref{app:sparse}) reported a crossover near 27--28 uses with four training resets charged. A single snapshot repaid its cost earlier in the high-signal setting. The result depends on a deliberately persistent subset, the quality criterion and the timing environment. It gives a reason to measure the full sequence of costs instead of extrapolating one query. A required correction poses a harder constraint. If the only copy of a source contribution is discarded, a future reader cannot buy it back by spending more time on the remaining summary.

\subsection{Limits of the evidence}\label{sec:limits}

The two spring studies estimate different quantities under different protocols. Their thresholds were design choices. The bank exchanges, crossed selection experiment and reliability ablations are exploratory. Graphs, worlds or full paths supply the sampling units. Repeated queries and coupled regimes do not supply additional independent observations. The physical analogy concerns the adjustment rule. These studies cannot establish a biological mechanism.

Numerical implementations can spend the same number of evaluations and reach different points. Appendix~\ref{app:controls} documents this discrepancy and a separate timing error in an excluded test harness. The changed-target comparison used its own per-episode deadlines.

The source studies assume known identities and a small set of possible accuracies. A further limitation concerns how beliefs guide action. In a separate scalar study our group compared weighting an observation by its estimated probability $q$ with using $q^4$. Under contamination coupled to process change, estimates remained close to the specified posterior, yet the power rule raised mean squared error by 0.013611 \cite{symmemexp010}. That unpublished comparison uses a different process and loss. It illustrates the cost of acting poorly on accurate beliefs.

\section{Conclusion}

What would a spring have to remember in order to find its way back? It could carry a record of how far it had been stretched. The assembly might then settle near an earlier configuration even though no part of it had recorded the coordinates of the whole. Or a solver could write down the coordinates and put the assembly back where it had been. Both can produce a convincing return. In the first case the history has changed the forces. In the second it has supplied a starting point.

The experiments show why it matters which achievement we credit. A learned arrangement of rest lengths guided fresh searches on the graph that shaped it. Much of its advantage disappeared when the solver could start from an answer it had already found. In the changed-target study no stored point won that competition. The placement of the displacements influenced every result, yet the evidence for a useful gain remained weak. In this setting the ability to guide a trajectory is easier to demonstrate than the ability to guide it somewhere better.

The witnesses in the opening example leave a different kind of trace. Their contributions cancel so completely that we can recover the entire present posterior without knowing which person said what. The lost distinction acquires a measurable value the moment one witness withdraws. Two histories that initially call for the same unique action now require incompatible choices. One bit of attribution lets the reader act optimally in both. No refinement of the common posterior can supply that bit.

A reader who encounters the same witness again faces a subtler problem. In our simulations it could learn much about that witness simply by counting positive reports. When yes and no are equally common, the way three answers fit together can still expose a reversal that no frequency count detects. The economical record changes with the questions the reader will face and with the failures it can tolerate. A small expected loss offers little comfort if the reader has promised to correct every record on request.

This suggests a direction for the study of morphogenesis. Follow an experience as it takes on a durable form, then ask what became easier to reconstruct and what became impossible to undo. In a network, the relationship between two residual patterns can matter more than the number of configurations saved. In an archive, a small collection chosen for the requests it must serve can outperform a larger collection chosen by price. In both cases the scientific question is which distinctions survive the transformation of a history into a structure. The most revealing experiment may be the one in which we hold today's answer fixed and change what we ask of it tomorrow.

\begingroup\small
\subsection*{Data, methods and authorship}
Appendix~\ref{app:all} gives the designs, proofs and scope of formal checks. The accompanying archive contains analysis code, transfer traces, seeds for the source simulations and the published budget table \cite{candler}. The main spring comparisons use archived observations. Some earlier solver histories are unavailable.

Justin Candler directed the research and specified the questions and evaluation constraints. AI assistants contributed to implementation, analysis, mathematical derivations, literature review, drafting and consistency checks. Checks performed by related model instances sharing the same environment are internal. No independent replication is claimed.
\endgroup
\clearpage
\appendix
\numberwithin{equation}{section}
\counterwithin{table}{section}
\renewcommand{\theHequation}{app.\thesection.\arabic{equation}}
\renewcommand{\theHtable}{app.\thesection.\arabic{table}}
\renewcommand{\theHtheorem}{app.\thesection.\arabic{theorem}}
\makeatletter
\def\@seccntformat#1{\ifcsname appformat@#1\endcsname\csname appformat@#1\endcsname\else\csname the#1\endcsname\quad\fi}
\def\appformat@section{Appendix~\thesection\quad}
\makeatother
\section{\texorpdfstring{Methods, proofs and verification}{Appendix A. Methods, proofs and verification}}\label{app:all}
A lower energy can result from more search, a better starting point or a change in the objective. Sections~\ref{app:design} and~\ref{app:controls} describe how we separated these effects and where the comparisons still leave them entangled. Section~\ref{app:geometry} gives the conditions under which structural adjustment preserves a preference. Section~\ref{app:correction} establishes which distinctions must survive a future withdrawal. Section~\ref{app:formal} identifies the statements covered by the archived formal checks.

\subsection{Structural accommodation in spring networks}\label{app:design}

\subsubsection{What a lower energy means}

A spring network can return to a familiar configuration more often, reach lower energies on fresh starts, or find a better solution within a fixed computational budget. Each property requires a different comparison. Repeated imprinting isolates the first. A second relaxation on an unchanged objective measures how much of the apparent gain can come from additional numerical work. Keeping the best configuration found so far tests whether changing the springs adds value beyond remembering a solution.

Among these preliminary studies, the strongest result under a prespecified test came from six fresh queries on each of 16 graphs after training. Accommodation beat independent restarts on 14 graphs. A search that perturbed the better of a fresh solution and a stored one beat accommodation on 14 of the same 16 graphs. The distinction matters whenever the system can retain a useful answer directly.

\subsubsection{Physical model and readout}

We implemented the spring model from the published specification of Buckley and colleagues \cite{buckley2024natural}. We chose the reset distribution, discrete update rate and numerical solver.

Place $N$ labelled particles in the plane. Include each undirected edge independently with probability $p$. Draw each reset uniformly and independently from $[-1,1]^2$ per particle and subtract the centroid. Set stiffness and initial rest lengths to one. For edge set $G$ and rest lengths $L$, use

\[
r_{ij}(x)=\sqrt{\|x_i-x_j\|^2+10^{-24}},\qquad
E_L(x)=\tfrac12\sum_{ij\in G}(r_{ij}(x)-L_{ij})^2.
\]

Let $y$ be the result of relaxing a reset under the current lengths. During training, natural induction updates $L\leftarrow(1-\alpha)L+\alpha r(y)$. The readout starts at $y$, relaxes under the original unit lengths and scores only that original objective. Fresh assays hold the trained lengths fixed. Every graph learns its own length vector. A fresh reset tests reuse on the same graph and objective.

These preliminary continuous studies used SciPy L-BFGS-B with analytic gradients, function tolerance $10^{-13}$, gradient tolerance $10^{-8}$ and at most 30 line-search steps. The pilot used a Numba implementation and subsequent studies used a C kernel. The reported energies include outcomes that reached a numerical limit. Only the geometric classification below requires a stationarity check.

\par\noindent\textbf{Sign convention.} The preliminary studies report $100(A_g/C_g-1)$, with $A_g$ the adaptive score and $C_g$ the stated control score. \emph{Negative values favor accommodation.} To compare them with the positive gain convention of Equation~\eqref{eq:gain}, reverse the sign and exchange the interval endpoints. We average graph contrasts after computing the relevant score within each graph. An assay mean and a best value attained by a deadline answer different questions. 

\subsubsection{How the controls change the interpretation}

The pilot paired five methods on identical starts. The frozen arm left all lengths unchanged. Alongside natural induction, one arm repeatedly imprinted the first relaxed target, one used the unrelaxed reset lengths and one independently permuted the relaxed edge targets at each update. Every arm, including the frozen control, took two passes per start. The design used 32 training resets, 24 assays, $\alpha=0.08$, a 600-iteration limit per pass and seeds 7101--7112 in each size stratum. All 13,440 solves reported success.

\begin{table}[htbp]
\centering\small
\caption{Mean changes relative to the frozen control. Negative values indicate lower energy. The last column is the ratio of evaluation counts.}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$N,p$ & Natural, 95\% interval & Imprint & Unrelaxed & Permuted & Ratio\\\midrule
 15, 0.9  &  $-$1.259\% [$-$2.157, $-$0.416]  &  $-$1.851\%  &  $-$1.019\%  &  $-$1.032\%  &  1.40 \\
 30, 0.5  &  $-$1.932\% [$-$2.720, $-$1.108]  &  $-$0.469\%  &  $-$1.044\%  &  $-$0.331\%  &  1.59 \\
\bottomrule
\end{tabular}
\end{table}

The pilot intervals use 10,000 paired graph bootstrap draws within stratum, seed 83300. Size and density vary together. Imprint outperformed natural induction in the smaller stratum, and even permuted updates sometimes improved mean readout. A retrospective comparison of best energies favored natural induction on 17 of 24 graphs at absolute tolerance $10^{-7}$. Multistart used complete original-objective solves fitting within the adaptive evaluation count. The first over-budget attempt was recorded separately. This prefix comparison cannot establish a live CPU advantage.

\paragraph{Separating refinement from accommodation.}

A factorial study crossed $N=15,30$, $p=0.3,0.8$, $\alpha=0.02,0.08,0.20$ and 60 or 300 iterations per pass with seeds 21001--21006. Thresholding the same edge draws at both densities produced nested graphs at each size and seed. Disconnected graphs remained eligible. The training and assay counts were unchanged. Each graph and cap shared a single one-pass frozen control across rates. At $N=15,p=0.3$ and 300 iterations, only three of six frozen means exceeded the $10^{-10}$ denominator threshold. Absolute differences per edge retained all six graphs.

A separate exploratory control, specified during data collection before outcome review, repeated both passes on the original objective using the same starts across 48 graph and cap combinations. Its 2,688 first-pass readouts reproduced the frozen energies. At $N=30,p=0.8,\alpha=0.08$ and 60 iterations, the adaptive advantage of 0.0019987 energy units per edge decomposed into 0.0004096 gained by an extra fixed pass and 0.0015891 remaining against that second pass. Extra refinement accounted arithmetically for 20.5\% of the gap here and 85.5\% at $N=15,p=0.3$. At 300 iterations the mean refinement was at most $2.0\times10^{-15}$ per edge. The decomposition measures sensitivity to the solver limit. Equal pass counts still allow unequal costs.

\paragraph{Recurrence and improvement can diverge.}

A larger panel used three graphs with $N=300,p=0.5$, seeds 31001--31003, 800 training resets, 1,000 assays and 600 iterations per pass. Together the factorial and large panels comprised 636 arm runs, 29,568 training readouts, 26,976 assays and 105,000 solves. The factorial runs reached their caps on 9,738 of 32,256 adaptive first passes and 4,643 of 34,944 original passes. At scale all 16,200 adaptive first passes succeeded and 57 of 21,600 original passes reached the cap.

For geometric comparisons we required solver success and $\|\nabla E_{\mathbf{1}}\|_\infty/\max(1,2|G|/N)\le10^{-6}$. We aligned centered configurations by orthogonal Procrustes, allowing reflections with particle labels fixed. Greedy clustering in assay order assigned each shape to its first representative within root-mean-square displacement $10^{-4}$. The grouping can depend on order. We counted a stationary assay as an improvement beyond the frozen sample if it lay outside that tolerance of every stationary frozen training and assay endpoint and beat the best frozen energy $b$ across all readouts by more than $10^{-7}\max(1,|b|)$.

\begin{table}[htbp]
\centering\small
\caption{Three large graphs. Negative changes indicate lower energy than in the frozen control. The fourth and fifth columns count assays.}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Procedure & Energy & Change & Stationary & Improved & CPU (s)\\\midrule
 Frozen  &  1608.6607  &  0\%  &  2,948  &  ---  &  112.47 \\
 Imprint, 0.08  &  1602.5377  &  $-$0.3812\%  &  3,000  &  0  &  14.37 \\
 Natural, 0.02  &  1577.3191  &  $-$1.9489\%  &  2,976  &  2,269  &  133.52 \\
 Natural, 0.08  &  1590.9197  &  $-$1.1027\%  &  2,983  &  357  &  154.45 \\
\bottomrule
\end{tabular}
\end{table}

Imprint returned to the first training readout on 2,990 assays. Its mean best assay energy was 1593.85 against 1583.20 for frozen. The distinction was sharper in the factorial study at $N=30,p=0.8,\alpha=0.08$ and 300 iterations. Imprint recovered the first readout 121 times in 144 assays while mean energy rose 0.737\%. Natural induction returned near any of its training readouts only twice while mean energy fell 3.292\%. At scale the recurrence and improvement counts survived tolerances $10^{-3}$ and $10^{-2}$. The 2,269 observations count visits, including repeats. Three sampled graphs cannot establish the number of distinct attractors or their global accessibility.

\paragraph{An exact check on accessibility.}

A finite companion model removes uncertainty about which states the original solver can reach. We enumerated all 728 connected labelled simple graphs on five vertices and all $32^2$ ordered binary training and assay resets $(u,x)$ per graph. With $d_{ij}=|x_i-x_j|$, descent $R$ minimizes $\sum(1-d_{ij})^2$ by repeatedly taking the single bit flip with greatest strict improvement, breaking ties by lowest index. For $t=R(u)$, let $S_t$ use the same descent rule on $\sum(2d_{ij}(x)-1-d_{ij}(t))^2$, corresponding to one half-rate update.

Across 745,472 pairs, original energy totaled 847,424 for $R(x)$, 868,420 for $R(S_t(x))$, 845,444 for a raw target $R(S_u(x))$ and 754,636 for retaining the better of $R(u)$ and $R(x)$. Accommodation improved 58 graph means, worsened 450 and tied 220. Every final readout belongs to the image of $R$. Idempotence also gives $R(R(x))=R(x)$, so an extra fixed pass has no effect here. Changing the distribution over reachable states suffices to change mean energy. The census covers this discrete model exactly. It neither equates computational cost nor establishes the same support property for capped continuous solvers.

\subsubsection{What survives a resource constraint}

The prospective studies used local protocols fixed before execution. Their primary tests were one-sided exact sign tests for an adaptive advantage, omitting ties and applying Holm correction within each study at 0.05. Descriptive 95\% intervals quantify mean differences. The sign tests address how often adaptation wins. A mean interval below zero can therefore accompany a failed primary test.

\begin{table}[htbp]
\centering\small
\caption{Resource comparisons. Negative changes favor accommodation. Counts give wins, losses and ties for accommodation. The last column gives the adjusted one-sided sign-test probability.}\label{tab:prebudget}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}L{.34\linewidth}rrr@{}}
\toprule
Design and comparator & Change, 95\% interval (\%) & W / L / T & Adjusted $p$\\\midrule
 30 particles, 2 s, multistart  &  $-$1.0974 [$-$2.2248, $-$0.0079]  &  15 / 9 / 0  &  0.307456 \\
 30 particles, 2 s, iterated local search  &  +1.4020 [$-$0.0716, +3.0240]  &  9 / 15 / 0  &  0.924205 \\
 300 particles, 0.8 s, multistart  &  +0.0716 [$-$0.1113, +0.2545]  &  5 / 7 / 0  &  1 \\
 300 particles, 0.8 s, two fixed passes  &  +0.2270 [+0.0303, +0.4237]  &  2 / 9 / 1  &  1 \\
 300 particles, 0.8 s, iterated local search  &  +1.1005 [+0.8913, +1.3096]  &  0 / 12 / 0  &  1 \\
 300 particles, fresh queries, multistart  &  $-$0.2743 [$-$0.3876, $-$0.1610]  &  14 / 2 / 0  &  0.006271 \\
 300 particles, fresh queries, two fixed passes  &  $-$0.2217 [$-$0.3651, $-$0.0784]  &  12 / 4 / 0  &  0.076813 \\
 300 particles, fresh queries, incumbent perturbation  &  +0.4658 [+0.2334, +0.6983]  &  2 / 14 / 0  &  0.999741 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{CPU deadlines.} The score was the best original energy evaluated and copied before the deadline, including eligible intermediate iterates. Randomized arm order and single-thread process CPU accounting included method allocation, random draws, updates, interrupted work and incumbent maintenance. Common setup and warmup were excluded. Multistart drew independent resets. Iterated local search perturbed the incumbent with centered Gaussian noise at successive scales 0.02, 0.08, 0.25 and 0.75, then used a fresh reset and repeated.

At 30 particles, seeds 41001--41024 each supplied two dependent densities, 0.3 and 0.8. We averaged their percentage contrasts within seed before testing and resampled 24 seed clusters 10,000 times with seed 89001. Ties used a per-graph energy tolerance of $10^{-7}\max(1,E_{\mathrm{initial}})$, expressed relative to the comparator and averaged over densities. Both 300-particle studies used exact ties. All 30-particle adaptive runs finished 32 updates at rate 0.08 with a 300-iteration cap. They averaged 10,421 original and 12,352 adaptive evaluations. The maximum overrun was 9.61 ms. The 512 MiB ceiling and identical mean named allocations of 6,203 bytes reflect a shared harness with unused arrays. Peak process memory was shared across sequential runs.

At 300 particles, seeds 61001--61012 used $p=0.5$, a common first start, rate 0.02 and 120 iterations per pass. Eleven runs finished three of four planned updates and one finished two. The maximum overrun was 14.06 ms. A separate diagnostic completed four updates and two fresh assays on each graph. A second fixed pass lowered mean energy 0.4148\% relative to one pass. Accommodation lowered it 0.5459\% against one pass and 0.1312\% against two, with the latter interval spanning $-$0.3531\% to +0.0907\%. Of 144 solves, 138 lacked solver success. Both 300-particle designs use descriptive paired $t$ intervals.

\paragraph{Completed training.} Following profiling on seeds 62001--62002, the fresh-query study used seeds 63001--63016 at $N=300,p=0.5,\alpha=0.02$. Each arm received four training episodes followed by six queries without further updating. Each episode allowed two passes of 128 objective and gradient evaluations. Unused calls expired. All arms stored their best training configuration. Accommodation scored only the best original evaluation in its second pass. Fixed controls could score either pass. They continued from the first result, drew a fresh second start, or perturbed the better of the first result and the training incumbent with centered Gaussian noise of scale 0.08. The primary score averaged six fresh query energies within graph.

Allowing direct return of the training cache changed the contrast with incumbent perturbation to $-$0.0187\% [$-$0.1753, +0.1379], with eight wins and eight losses. Each cache used 4,800 bytes. Adaptive lengths added 179,261 bytes on average. Accommodation used about 2,505 evaluations per graph against 2,316 for incumbent perturbation. CPU time varied. Independent energy checks ran outside the allowance. Of 1,280 passes, 1,110 ended without solver success. These outcomes describe bounded searches. The only primary advantage surviving correction concerns fresh queries against independent restarts.

\subsubsection{Analysis deviations and archival limits}

The factorial and scale analyzer stopped when a permitted empty set of stationary assays produced a floating-point array in a Boolean conjunction. Data collection was complete. The failure preceded summary tables, figures and inspection of aggregate outcomes. The corrected analyzer explicitly typed that array as Boolean. The study archive records the original code, failure and regression test. The estimands, eligibility rules, seeds and tests were unchanged. Reported results use the corrected execution.

A process timeout interrupted the fresh-query study after 12 complete graph records. Execution resumed for the four missing records only. The first missing seed may have begun before termination. No completed graph was replaced. The factorial, scale and associated control archive holds 198 raw files under separate access controls. The 300-particle deadline study has graph-level outputs and an archive receipt in the repository. Its raw timing files require the original separate archive. A new run would measure a different timing realization.

\FloatBarrier
\subsection{Additional controls on search and reuse}\label{app:controls}

\subsubsection{Placement and displacement size}

A comparison between the largest changes and an equal number of random changes can mistake amplitude for information. On a single development graph, keeping the largest tenth of the displacements gave a Euclidean norm of 2.2675. A random tenth had norm 1.1453. In this example the selected set lost by $0.3475\%$ to a control matched for norm. Retaining the exact signed values and permuting their locations controls both scale and shape of the displacement distribution. It still gives the random control access to information that had to be learned.

The same distinction affects which coordinates a rule selects. Ranking by $\left|\sum_t\Delta d_{it}\right|$ rewards a large net movement. Ranking by $\sum_t|\Delta d_{it}|$ can instead select a coordinate that oscillates and ends near its starting point. A twelve-graph pilot using the second definition had median gain $-0.0235\%$ against shuffled placement at equal calls. Four graphs cleared $0.25\%$. These observations cannot evaluate the first definition or supply new observations for a prospective test chosen after the comparison.

\subsubsection{What equal time requires}

Suppose the competing procedures take times $t_A,t_B$ at equal calls and a controller gives $B$ an additional allowance $\max(t_A-t_B,h)$, with $h\geq0$. Even if $t_A-t_B$ is symmetric around zero and $h=0$, the expected extra allowance is $\E|t_A-t_B|/2$ when the expectation exists. A rule intended to correct an imbalance can therefore create one.

In the twelve-graph pilot the nominally time-matched control received extra calls on all 31 of 72 queries on which the selected method was already faster. The two extended controls ran last, restarted their numerical search after call 128 and averaged 6.64 and 9.04 extra calls. These comparisons cannot identify the benefit of spending a common amount of time on the two methods. A separate attempt to validate a graph-level budget divided a discrepancy by the number of queries twice. For six 20 ms queries against six 19 ms queries, the total difference of 6 ms is 5\% of a 120 ms budget. Averaging the individual differences after dividing by the full budget gave only $0.83\%$, passing a 1\% check. It also denied the fixed comparator access to cached solutions in all twelve test cases. We exclude those synthetic checks from the estimates of search quality.

Timing also matters when the procedure is otherwise well defined. In the matched fixed-objective study, imposing the pilot median cutoff of 0.86998 CPU seconds on completed trajectories left only 48 graph pairs with both results available. None met the practical margin. Censoring late outcomes cannot tell us what a method would have returned had it been required to stop earlier. In another eight-case resource comparison the same post hoc 0.20-second eligibility limit admitted none of the cases on one machine and all eight on another.

Equal evaluation counts in turn leave substantial discretion to a numerical implementation. On the first reset of development graph 766200 the recompiled original solver recovered the archived energy 1601.436700 and the recorded coordinate digest. A second implementation with the same pair of 128-call budgets gave 1601.294923. The source of this discrepancy remains unresolved. Evaluating the objective at a returned point checks its score without identifying the search path.

\subsubsection{A persistent sparse signal and its disappearance}\label{app:sparse}

In an exploratory family of six stationary sparse trusses, four training resets and mask selection consumed about 13.90 milliseconds. The measured mean net wall-time savings for the sparse double-precision rule were $-13.38$, $-11.92$, $-6.04$ and $+19.48$ milliseconds at 1, 4, 16 and 64 uses, respectively. A crossover estimate near 27--28 uses depends on how the acquisition cost is allocated. A one-snapshot comparison reached its estimated crossover near seven uses. The setting deliberately made the same subset useful again. With drift the four-reset rule instead lost 14.39 milliseconds by use 64. On the null condition it used about 161 more calls. These small development panels motivate measuring several horizons directly. Their timings are not performance estimates for the dense spring distribution.

\subsubsection{Reproducing the source experiments}\label{app:repeat}

Regenerating the withdrawal experiment gave identical worlds, truth keys, predictions and aggregate results. Of 5,760 scored rows, 18 differed only in the final digits of the Brier score, with maximum absolute difference $5.56\times 10^{-17}$ or less. The repeated-source experiment reproduced all 72 summary rows. For sequential tracking the 135 score rows, 25 ablation rows, 35 detection rows and five planned comparisons agreed numerically with the archived tables. We regenerated the 1,080 round-level rows used for the figure. These are same-code checks on the original seeds.

\subsubsection{Reading the paired evidence}

In the shifted-target study we reconstruct each percentage from the sum of six scores per procedure and graph. We compare the two procedures within graph, then average the 114 percentages. The descriptive limits use the paired standard error and the 97.5th percentile of Student's $t$ distribution with 113 degrees of freedom. Unit-target comparisons use one extra query. In the bank exchange, 63 graphs had identical bank digests before the exchange. Restricting to the other 51 avoids counting those identities as evidence that the bank is irrelevant. In each direction all 306 of the remaining queries still had equal output digests. The comparison holds the procedure and evaluation count fixed.

For the text experiment, replacing a document identifier changes which physical document its label names. We therefore invert the relabelling before comparing citations. Filtering removed dependent retellings using supplied annotations and shortened the prompts. The replay prompts contained roughly 1.20 times as many tokens in the synthetic set and 1.43 times as many in the article set. These observations leave sensitivity to context length, position and content confounded. No human consensus labels or real-time retrieval performance are assumed.
\subsection{What a stored distinction preserves}\label{app:geometry}
Here $d(x)$ denotes the vector of measured edge lengths, written as $\ell(x)$ in Section~\ref{sec:search} and $r(x)$ in Appendix~\ref{app:design}. The adjustable rest lengths $\ell$ correspond to $L$ in the preliminary studies and to $\mathbf{1}+d$ during training in Section~\ref{sec:search}. We allow a separate stiffness $k_i$ on each edge. All experiments used $k_i=1$. The residuals $r(x)$ in Section~\ref{sec:shift} are measured lengths minus the unit targets.
\subsubsection{What accommodation contracts, and what it can consolidate}
\label{math:accommodation}

Fix a finite edge index set $I$, positive weights $k_i>0$, a space $X$ of
configurations, and a distance map $d:X\to\mathbb R^I$. For distance vectors
$v,u$, define the weighted squared discrepancy
\[
 D_k(v,u)=\sum_{i\in I} k_i(v_i-u_i)^2.
\]
For a rest vector $\ell\in\mathbb R^I$, the exact-real energy is
\[
 E_\ell(x)=\tfrac12 D_k(d(x),\ell).
\]
After selecting a configuration $x$, accommodation with rate $a$ changes the
rest vector to $\ell_a=(1-a)\ell+a d(x)$. The selected configuration is held
fixed during this update. The following identities are algebraic and do not
require $x$ to be a minimizer.

\begin{theorem}[Accommodation gap and fixed-position contraction]
\label{math:gap}
For all real $a$, rest vectors $\ell$, and configurations $x,y$,
\begin{align}
 E_{\ell_a}(y)-E_{\ell_a}(x)
 &= (1-a)\bigl(E_\ell(y)-E_\ell(x)\bigr)
       +\tfrac a2 D_k(d(y),d(x)),
       \label{math:eq-gap}\\
 E_{\ell_a}(x)&=(1-a)^2 E_\ell(x).
       \label{math:eq-contract}
\end{align}
For $0\leq a\leq1$, the second expression does not exceed $E_\ell(x)$.
This compares the old and new objectives at the same configuration.
It does not show improvement of $E_\ell$ after subsequent relaxation.
\end{theorem}

\begin{proof}
Put $u=d(x)$ and $v=d(y)$. For one coordinate, direct expansion gives
\[
 (v_i-((1-a)\ell_i+a u_i))^2
 -(u_i-((1-a)\ell_i+a u_i))^2
 = (1-a)\bigl((v_i-\ell_i)^2-(u_i-\ell_i)^2\bigr)
       +a(v_i-u_i)^2.
\]
Multiplying by $k_i/2$ and summing proves
\eqref{math:eq-gap}. The identity
$u_i-((1-a)\ell_i+a u_i)=(1-a)(u_i-\ell_i)$ proves
\eqref{math:eq-contract} after squaring and summing. With nonnegative weights,
$E_\ell(x)\geq0$, and $0\leq a\leq1$ implies $(1-a)^2\leq1$.
\end{proof}

\begin{corollary}[Conditional lock of a distance vector]
\label{math:lock}
Suppose $x$ is a global minimizer of $E_\ell$ over $X$ and $0<a\leq1$.
Then for every $y$ with $d(y)\ne d(x)$,
$E_{\ell_a}(x)<E_{\ell_a}(y)$. Thus $d(x)$ is the unique minimizing
distance vector among the feasible distance vectors after accommodation.
This need not give a unique configuration.
\end{corollary}

\begin{proof}
The first term on the right of \eqref{math:eq-gap} is nonnegative by global
minimality and $a\leq1$. Since the weights are strictly positive and the
distance vectors differ, at least one term of $D_k(d(y),d(x))$ is positive
and none is negative. The second term is therefore strictly positive.
Configurations with the same distance vector have identical energy for
every rest vector and are not distinguished by this argument.
\end{proof}

The global-minimizer hypothesis is substantive. A local optimizer's success
flag, a small gradient, or membership in the best observed sample does not
establish it. Rotations, translations, reflections, and other distance-equivalent
embeddings can also prevent coordinate uniqueness. The formal particle model
uses
\[
 d_e(x)=\sqrt{(x_{i(e),1}-x_{j(e),1})^2+
                     (x_{i(e),2}-x_{j(e),2})^2+\varepsilon^2}.
\]
The unsmoothed case has $\varepsilon^2=0$; the numerical objective uses a
squared smoothing term $10^{-24}$. The Lean statements cover the exact-real
formula, not floating-point evaluation, optimizer decisions, or certification
of the global-minimizer premise.

\begin{proposition}[Capture threshold and repeated fixed imprint]
\label{math:capture}
Let $u$ be a chosen distance vector and $v$ a competitor. Put
$g=D_k(v,\ell)-D_k(u,\ell)<0$ and $h=D_k(v,u)>0$. After accommodation toward
$u$, its ranking becomes no worse than that of $v$ exactly when
\[
 a\geq\frac{-g}{h-g}.
\]
The threshold lies strictly between zero and one. Repeating accommodation
toward the same fixed $u$ for $m$ updates gives
\begin{equation}
 \ell_m=(1-a)^m\ell_0+\bigl(1-(1-a)^m\bigr)u.
 \label{math:eq-repeat}
\end{equation}
For $0<a<1$ this converges to $u$, regardless of whether $u$ was favorable
under the original objective.
\end{proposition}

\begin{proof}
The squared-discrepancy version of \eqref{math:eq-gap} gives the new
competitor-minus-chosen gap $g+a(h-g)$. Since $h-g>0$, this is nonnegative
if and only if $a\geq-g/(h-g)$. Both $-g$ and $h$ are positive, giving
$0<-g/(h-g)<1$. For the second claim, $m=0$ is immediate. If the formula
holds for $m$, substituting it into
$\ell_{m+1}=(1-a)\ell_m+a u$ produces the formula for $m+1$.
Finally $(1-a)^m\to0$ for $0<a<1$.
\end{proof}

An exact scalar counterexample makes the limitation concrete. Take
$\ell=9/10$, $u=2$, $v=0$, and $a=1/5$. Initially the competitor has
discrepancy $81/100$, whereas the chosen vector has $121/100$. After the
update $\ell_a=28/25$, the chosen discrepancy is $484/625$ and the
competitor's is $784/625$. Accommodation has reversed the ranking in favor
of an originally worse target. This is a two-point distance-vector example;
it is not a claim that its feasible set represents the full distance
manifold of a particular mechanical graph. Nor does the fixed-imprint
formula establish convergence when successive relaxation steps change the
target. The same algebra that explains consolidation therefore permits
consolidation of error.

\paragraph{Formal coverage.}
The weighted identities give a guarantee about a preference between configurations whose lengths are known. The repeated-imprint calculation and its limit are checked for a fixed target. A search that changes the target after each relaxation has different dynamics. The formal conclusions imply neither numerical convergence nor success in finding a global minimizer.

\subsubsection{A fixed final assay separates support from basin weights}
\label{math:assay}

Let $X$ now be a nonempty finite state space. Let $R:X\to X$ be a fixed
deterministic final assay using the original objective, and let $S:X\to X$
be an arbitrary preceding transformation, possibly representing many steps
of training and adaptation. For a reset distribution $\mu$, define
$P=R_\#\mu$ and $Q=(R\circ S)_\#\mu$, where $f_\#\mu$ denotes the law of
$f(X_0)$ for $X_0\sim\mu$.

\begin{theorem}[Final-assay image, idempotence, and a sharp expectation bound]
\label{math:assay-thm}
Every outcome under $Q$ lies in $R(X)$. If $R\circ R=R$, then
\[
 R(X)=\operatorname{Fix}(R),\qquad R_\# P=P,
 \qquad R_\# Q=Q.
\]
If additionally $\mu$ has full support, then
$\operatorname{supp}(P)=R(X)$, and hence
$\operatorname{supp}(Q)\subseteq\operatorname{supp}(P)$.
For any real-valued score $E$ on $R(X)$, put
$D=\max_{R(X)}E-\min_{R(X)}E$. Then
\begin{equation}
 \left|\mathbb E_Q E-\mathbb E_P E\right|
 \leq D\,\operatorname{TV}(Q,P),\qquad
 \operatorname{TV}(Q,P)=\tfrac12\sum_{y\in R(X)}|Q(y)-P(y)|.
 \label{math:eq-tv}
\end{equation}
The constant one in this bound is sharp over probability laws on a finite
image with $D>0$.
\end{theorem}

\begin{proof}
For every $x$, $R(S(x))$ belongs to $R(X)$ by definition of image. If
$y=R(x)$ and $R$ is idempotent, then $R(y)=R(R(x))=R(x)=y$.
Conversely, if $R(y)=y$, then $y$ is the image of itself. This proves the
image/fixed-point equality and also shows that applying $R$ to an outcome
already in the image leaves it unchanged, proving both pushforward identities.
For any $y\in R(X)$ choose a preimage $x$; full support gives
$P(y)\geq\mu(x)>0$. The reverse support inclusion always holds.

For the bound, write $\Delta(y)=Q(y)-P(y)$ and
$m=\min_{R(X)}E$. Since $\sum_y\Delta(y)=0$,
\[
 \mathbb E_Q E-\mathbb E_P E
 =\sum_y(E(y)-m)\Delta(y).
\]
The positive and negative parts of $\Delta$ each have total mass
$\operatorname{TV}(Q,P)$. As $0\leq E(y)-m\leq D$, the displayed sum
is at most $D\operatorname{TV}(Q,P)$ and at least its negative.
If $y_-,y_+$ attain the extreme scores, take
$P=\delta_{y_-}$ and
$Q=(1-t)\delta_{y_-}+t\delta_{y_+}$ for $0<t\leq1$.
Their total variation is $t$ and their expectation difference is $tD$.
Thus no smaller universal coefficient can replace one. This sharpness
statement concerns the class of laws on the image; it does not assert that
every pair is generated by a given fixed $(R,S,\mu)$.
\end{proof}

The theorem permits a large performance change through changed basin
weights while final-assay support cannot expand beyond the original image; it can shrink. For example, with the identity assay on $\{0,1\}$ and $S$ constantly zero, full-support resets yield both original outcomes but only zero after adaptation. Conversely, observing a
new final state in a finite sample does not establish a new original-assay
fixed point: a frozen sample may simply have missed it. Full support of $\mu$ is sufficient. The exact condition is positive mass in every nonempty fiber of $R$. Idempotence is also a real restriction. For the map swapping
zero and one, the image is both states but the fixed-point set is empty.
A budgeted numerical relaxation can likewise move again on a second pass.
The theorem neither denies new attractors under the learned objective nor
identifies the fixed points of a stochastic or non-idempotent solver.

\paragraph{Formal coverage.}
The image statements in \texttt{BasinReadout} and the finite laws in \texttt{Assay} distinguish the support of an outcome distribution from the probabilities assigned to its members. The sharp coefficient in (\ref{math:eq-tv}) is the classical bounded-observable estimate \cite{levinperes2017markov}. The formal sharpness example places unit mass at opposite ends of a two-point score range.

\subsubsection{When better individual attempts survive a compute budget}
\label{math:attempts}

Suppose lower scores are better. Let $F(z)$ and $A(z)$ be the cumulative
distribution functions of a fixed and an adaptive method's individual
attempt scores. Let $M_{F,m}$ and $M_{A,n}$ be the respective minima of
$m\geq1$ and $n\geq1$ independent, identically distributed attempts within
each method. Cross-method independence is not required for a comparison of
their marginal laws.

\begin{proposition}[Independent-attempt budget criterion]
\label{math:attempt-thm}
The adaptive minimum is first-order stochastically no worse than the fixed
minimum if and only if, for every real threshold $z$,
\begin{equation}
 (1-A(z))^n\leq(1-F(z))^m,
 \quad\text{equivalently}\quad
 A(z)\geq1-(1-F(z))^{m/n}.
 \label{math:eq-attempt}
\end{equation}
If both minima are supported on a common bounded interval, this condition
implies that the adaptive minimum's expected score is no larger.
\end{proposition}

\begin{proof}
The event that a minimum exceeds $z$ is the intersection of the events that
every attempt exceeds $z$. Independence and identical marginal laws give
$\Pr(M_{F,m}>z)=(1-F(z))^m$ and
$\Pr(M_{A,n}>z)=(1-A(z))^n$. First-order stochastic comparison for a
smaller-is-better score is exactly the stated comparison of survival
probabilities at every threshold. Taking the increasing $n$th-root map on
$[0,1]$ yields the equivalent condition. If both minima lie in $[L,U]$,
the pointwise identity
$x=L+\int_L^U\mathbb{I}\{x>z\}\,dz$ and integration of bounded nonnegative
indicators yield
$\mathbb E M=L+\int_L^U\Pr(M>z)\,dz$. Integrating the survival inequality
proves the expectation claim.
\end{proof}

This is a distributional benchmark, not a theorem about the measured
iterated-local-search process. When $m=kn$ for integer $k$, a sufficient
algebraic condition is $s_A\leq s_F^k$ for the two one-attempt survival
probabilities: raising to $n$ gives $s_A^n\leq s_F^{kn}$. The general power comparison follows from the independence and equal marginal assumptions in \texttt{Trials.survival}, followed by the increasing root transformation in \texttt{Trials.root}. The expectation proof uses integrability and a common lower bound, conditions satisfied on a common bounded interval.

The number of attempts must also be justified by a cost model. A comparison
with fixed integer counts can represent equal cost only if all training,
update, inference, selection, and reset costs are charged consistently.
Random or outcome-dependent stopping times cannot silently replace the
fixed $m,n$ in the formula. Correlation alone breaks it: if two Bernoulli
scores are always equal, each with probability $1/2$ of being one, their
minimum is one with probability $1/2$, not $(1/2)^2$. A better single-attempt
mean or a favorable threshold is likewise insufficient to establish the
all-threshold comparison in \eqref{math:eq-attempt}.

\subsubsection{Cache protection and its amortization threshold}
\label{math:cache}

Let a reusable cache supply a fixed score $c$, and let a proposed search
return score $Y$. Assume the method can legitimately compare these scores
under the task's objective, so its reported score is $\min(c,Y)$. In the
mechanical task the original energy is available to the method. In a future
task with a secret evaluation key, selecting the minimum of independently
scored outcomes is an oracle operation unless an admissible comparison
rule is separately justified.

\begin{proposition}[Expected cache gain and additive amortization]
\label{math:cache-thm}
Assume $c$ is finite and $g=\mathbb E[(c-Y)_+]$ exists and is finite,
where $(t)_+=\max(t,0)$. Then
\[
 \mathbb E[\min(c,Y)]=c-g.
\]
If $Y\geq b$ almost surely, then $0\leq g\leq(c-b)_+$.
Suppose $q\in\mathbb N$ queries each reuse this same cache and have the
same marginal gain $g$. With a nonnegative one-time cost $T$ and a
nonnegative incremental cost $k$ per query, expressed in specified
loss-equivalent units, search improves expected total loss plus cost over
cache-only reuse exactly when
\begin{equation}
 T<q(g-k).
 \label{math:eq-cache}
\end{equation}
Independence across queries is unnecessary for this expectation comparison.
\end{proposition}

\begin{proof}
If $Y\leq c$, then $c-\min(c,Y)=c-Y=(c-Y)_+$; if $Y>c$, both sides
are zero. Taking expectations gives the first identity. The lower bound
on $Y$ gives the pointwise inequality
$0\leq(c-Y)_+\leq(c-b)_+$ and therefore its expectation bound.
The cache-only expected total loss is $qc$. Linearity of expectation makes
the search policy's expected total loss plus incremental cost
$q(c-g)+qk+T$. Subtracting $qc$ yields $T-q(g-k)$, which is negative
exactly under \eqref{math:eq-cache}. Only the marginal means enter this
calculation.
\end{proof}

For $T\geq0$, strict improvement is impossible when $g\leq k$. When
$g>k$, it requires $q>T/(g-k)$; equality gives break-even. A declared
conversion between compute/storage and task loss is required to add them.
Without that conversion, results should instead report their separate
resource and quality coordinates. The proposition concerns a fixed cache
and homogeneous marginal gains. An evolving cache, distribution shift,
cache invalidation after source revision, or a changing search policy
requires a new expectation calculation. The expectation identity in \texttt{Trials.cache} assumes integrability of the gain itself. It allows the cost of a particular fresh search to have a heavy upper tail. The resulting threshold tells us when reuse pays under the stated assumptions. The value of $g$ still requires measurement.

\subsection{Maintaining responses to later corrections}\label{app:correction}

For a stored state $z$, let $o(z)$ be the current response. A continuation $c$ produces response $F(z,c)$. Include the empty continuation, with $F(z,\varnothing)=o(z)$. Equality for every continuation implies equality now. The converse fails even for two bits. For $z=(b,w)$, report $b$ and allow a probe that sets $b$ to $w$. States $(0,0)$ and $(0,1)$ agree now but disagree after the probe. Proposition~\ref{prop:withdrawal} gives a stronger example in which even all current expected utilities agree.

\subsubsection{An invariant for exact replay with ordered source updates}
\label{math:revision}

Let source identifiers belong to $G$. A received event is $(g,v,p)$,
consisting of an identifier, a version in a totally ordered set, and a
payload. Include a distinguished tombstone payload $\bot$. Assume two
events with the same $(g,v)$ have the same payload; otherwise a common
deterministic conflict-resolution rule must first be specified. Fix a map
$\phi$ from payloads into an abelian group $A$, with $\phi(\bot)=0$.
The contribution map, including any model parameters it uses, is fixed
throughout this statement.

For a finite history $h$, let $L_h(g)$ record the greatest received version
and its payload for $g$, when one exists. Tombstones remain in this map to
prevent obsolete events from reactivating a source. Its replay aggregate is
\[
 C(h)=\sum_{g\in\operatorname{dom}(L_h)}\phi(\operatorname{payload}(L_h(g))).
\]
Only finitely many terms are present. The evidence log itself retains all
events, while $L_h$ is its active projection.

\begin{theorem}[Latest-version incremental replay invariant]
\label{math:revision-thm}
Initialize an empty active map and aggregate $c=0$. On a new event for
$g$, ignore it if its version is no greater than the stored version.
Otherwise replace the stored entry and update
\begin{equation}
 c\longleftarrow c-\phi(p_{\mathrm{old}})+\phi(p_{\mathrm{new}}),
 \label{math:eq-replace}
\end{equation}
taking a missing old contribution to be zero. After every finite history
$h$, the stored map equals $L_h$ and $c=C(h)$. Any deterministic reader
of this aggregate therefore returns the same result as replay under the
same fixed model. The final projection and aggregate do not depend on
arrival order, provided the same finite events are received.
\end{theorem}

\begin{proof}
For the empty history both maps are empty and both aggregates are zero.
Assume the invariant for $h$ and append $(g,v,p)$. If its version is no
greater than the current maximum, that maximum and its payload are
unchanged; the equal-version case is consistent by hypothesis. Neither
the update rule nor replay changes the aggregate. Otherwise this event
becomes the new maximum for $g$, while every other source's maximum
remains unchanged. Write the old aggregate as
$r+\phi(p_{\mathrm{old}})$, where $r$ is the sum of the other active
contributions. The abelian-group laws give
\[
 (r+\phi(p_{\mathrm{old}}))-\phi(p_{\mathrm{old}})
                   +\phi(p)=r+\phi(p),
\]
which is precisely the new replay aggregate. This proves both parts of
the invariant by induction. Applying the same deterministic reader to
equal aggregates gives equal responses. Finally the maximal version for
each source is a property of the event set; commutativity makes the sum
independent of enumeration, proving arrival-order invariance.
\end{proof}

This invariant certifies consistency with a specified replay semantics,
not calibration against a misspecified data-generating process. If source
evidence is correlated but the reader multiplies independent likelihood
factors, replay equality can hold while the posterior is wrong. Changing
$\phi$ through learned parameters also requires recomputing or validly
transforming stored contributions; the fixed-model theorem does not cover
that change automatically. For an exact counterexample over the integers,
let one source have payload $p=1$ and contribution $\phi_\theta(p)=\theta p$.
At $\theta=1$ the aggregate is $c=1$. Changing $\theta$ to two while retaining
$c$ leaves it unequal to the new replay aggregate, which is two. If a later
tombstone update subtracts the old payload's contribution under the new
model, it produces $1-2+0=-1$, whereas replay gives zero. Recording a model
version and rebuilding affected contributions resolves the mismatch;
source-version ordering alone cannot do so. This is a written countermodel,
not a separately kernel-checked theorem. Source identifiers and versions are part of
the algorithm's information and storage budget. Keeping only the aggregate
does not generally permit the replacement operation.
If derived objects depend on several sources, a retraction must remove or
revalidate the affected supports and certificates. A conclusion may remain
justified through unaffected alternative supports. Correct transitive dependency
closure and certificate composition are separate obligations, not
consequences of this direct per-source summation invariant.

The formal event model assigns a fixed contribution to each source and version. A least element represents the absence of a report. A tombstone is a later version whose contribution is zero. These two entries can make the same contribution while behaving differently on delayed arrivals. The sum ranges over any finite set covering the sources in the history.

A concrete failure shows why those conditions matter. If a source's
version two tombstone is discarded completely, a delayed version one
positive event may be accepted as new, resurrecting retracted evidence.
Likewise, conflicting payloads at an identical version can make an
arrival-order tie rule produce different active evidence.

\subsubsection{How much of the past must an exact revision system retain?}
\label{math:continuation}

The following general argument is an application of classical
observational/continuation equivalence and the counting principle underlying
Myhill--Nerode methods~\cite{nerode1958linear}. We use it to specify the information obligation of
revision; we do not claim a new automata-theoretic lower-bound technique.

\begin{definition}[Response equivalence]
\label{math:eq-def}
Let $H$ be a nonempty finite set of histories, $\mathcal C$ a set of
admissible continuations, and $F:H\times\mathcal C\to Y$ the required
deterministic response. Write $h\sim h'$ if
$F(h,c)=F(h',c)$ for every $c\in\mathcal C$, and let $K$ be the number
of equivalence classes.
\end{definition}

\begin{theorem}[Sharp finite continuation-memory requirement]
\label{math:quotient}
For a deterministic encoding $e:H\to M$, an exact decoder on its image
exists if and only if
\begin{equation}
 e(h)=e(h')\quad\Longrightarrow\quad h\sim h'.
 \label{math:eq-fiber}
\end{equation}
Consequently every exact system has at least $K$ reachable encoded states.
With fixed-width $b$-bit memory, $b\geq\lceil\log_2K\rceil$.
This bound is attainable as a bound on encoded-state capacity by assigning
one code to each response-equivalence class.
\end{theorem}

\begin{proof}
If an exact decoder $d$ exists and two encodings are equal, then for every
$c$,
$F(h,c)=d(e(h),c)=d(e(h'),c)=F(h',c)$, proving necessity.
Conversely, for each reachable encoded state $m$, choose a history $h_m$
with $e(h_m)=m$ and set $d(m,c)=F(h_m,c)$. Condition
\eqref{math:eq-fiber} makes this independent of the chosen representative
and exact for every history. Distinct response classes must have distinct
representatives' encodings; hence at least $K$ states are reachable.
A fixed-width $b$-bit memory has at most $2^b$ states, so $2^b\geq K$.
Numbering the $K$ classes and encoding their indices in
$\lceil\log_2K\rceil$ bits attains the capacity bound, with the decoder
returning the representative class's response to each continuation.
\end{proof}

This is an exact deterministic storage theorem. It does not bound the
description length of the decoder, its query probes, update time,
certificate-search complexity, or total implementation bytes. A sequential
state machine additionally needs the response equivalence to be compatible
with allowed transitions so that updating a class is well defined. That
right-congruence condition is not implied by an arbitrary choice of
$(H,\mathcal C,F)$. Approximate answers and allowed error require a
separate packing or information argument.

Here is a revision-specific specialization with an explicit sharp bound.
Fix $n$ publicly named sources and $0\leq k\leq n$. A history is a sign
assignment $s\in\{-1,+1\}^n$ with exactly $k$ positive entries. Let
$O_0>0$ be finite prior odds, and fix an informative likelihood ratio $r>1$.
The specified odds reader is
\[
 O(s)=O_0\prod_{i=1}^n r^{s_i}
       =O_0 r^{2k-n}=:O_*.
\]
This is the Bayes odds update when the source factors are conditionally
independent and have the stated likelihood ratios. All assignments have
the same current model posterior $O_* /(1+O_*)$.

\begin{theorem}[Sharp storage for named-source deletion]
\label{math:deletion}
Suppose an autonomous deterministic encoding must answer exactly the model
posterior after deletion of any named source $j$, using its stored state
and $j$ but no external archive or source payload. It needs at least
\begin{equation}
 \binom nk\ \text{distinguishable states},\qquad
 b\geq\left\lceil\log_2\binom nk\right\rceil
 \label{math:eq-delete-bound}
\end{equation}
fixed-width bits. This encoded-state bound is attainable when $n,k,r,O_0$
and the source ordering are fixed common information and decoding time is
unconstrained.
\end{theorem}

\begin{proof}
Deleting $j$ gives odds $O_*r^{-s_j}$. If two assignments differ at $j$,
these odds are $O_*/r$ and $O_*r$, which differ because $O_*>0$ and
$r>1$. The map $o\mapsto o/(1+o)$ is injective on positive reals:
equality of two such fractions gives $o(1+o')=o'(1+o)$ and hence $o=o'$.
The deletion posteriors therefore differ. Any two distinct assignments
differ at some coordinate, so they belong to different response-equivalence
classes. There are exactly $\binom nk$ possible positive-source subsets.
Theorem~\ref{math:quotient} now gives the lower bound. For attainability,
enumerate the $k$-subsets of the fixed source set, store the index of the
positive subset, decode membership of $j$, and return the corresponding
odds and posterior. The index uses the stated number of bits.
\end{proof}

This result distinguishes current-answer sufficiency from
revision-response sufficiency. It does not claim that every general
memory implementation is optimally compressed by this encoding. The
specialization fixes public source identities and parameters, excludes
external lookups, and charges only the encoded state. The bound is zero
when $\binom nk=1$. If $r=1$, deletion responses coincide and the stated
separation proof fails; a degenerate prior also destroys posterior
separation. If a deletion request supplies the removed sign, or an
external archive supplies it, the autonomous-state lower bound no longer
applies to the local aggregate alone. Those resources must instead be
charged explicitly.

\paragraph{Formal coverage.}
In \texttt{Retention.capacity}, each distinct response function names one equivalence class. In the deletion model the code space is a finite type with $2^b$ elements. Theorem~\ref{math:deletion} is expressed as an equivalence between the existence of an encoder and decoder and the inequality $\binom nk\leq 2^b$. This form includes the case of one possible assignment. The explicit choice of code is immaterial to the bound, which places no restriction on the decoder's time.

\subsubsection{A bounded archive-probe extension}
\label{math:probes}
The autonomous-storage assumption can be relaxed only by specifying what the
external access returns. An ordinary binary decision tree gives a useful bound for the complete vector of responses.

\begin{proposition}[Full deletion signature with binary archive probes]
\label{math:probe-thm}
In the named-deletion family of Theorem~\ref{math:deletion}, let an exact
deterministic decoder receive a fixed-width $b$-bit encoding of the history.
The decoder, public parameters and source ordering are fixed independently of
that history. Its code and the binary probe responses below are its only
history-dependent information. In addition, it may make at most $T$ adaptive membership probes to
the source archive, each returning only the one bit specifying whether the
named source has a positive sign. If the decoder must return the entire
named-deletion response signature for every size-$k$ positive subset, then
\[
 2^{b+T}\geq\binom nk,
 \qquad b+T\geq\left\lceil\log_2\binom nk\right\rceil.
\]
For $n=8$, $k=4$, and $b=0$, the worst-case minimum probe count is seven.
\end{proposition}

\begin{proof}
Fix one possible stored code. All subsequent probe choices and the final
output are determined by this code, the fixed public parameters, and the
preceding binary answers. Hence its execution is a binary decision tree of
depth at most $T$, with at most $2^T$ leaves; early-stopping paths may be
padded for counting. Distinct positive subsets have distinct full deletion
signatures by Theorem~\ref{math:deletion}. Two such subsets with the same
stored code therefore cannot reach the same output leaf. There are at most
$2^b$ codes, so counting all leaves gives the first inequality and taking
base-two logarithms gives the second. For $n=8,k=4$, there are 70 subsets,
which exceeds $2^6$ and is at most $2^7$. With no stored code, seven probes
are necessary. Probing any seven named sources is sufficient: the known
total of four positive signs determines the eighth sign, after which all
eight exact deletion responses can be computed. Thus seven is attained.
\end{proof}

The bound charges history-dependent stored information and binary responses,
not the fixed decoder's description, local arithmetic, source-name bytes or
certificate construction. It concerns the complete signature. For an isolated
query deleting one specified source, a single membership probe and the public
total suffice, regardless of how many histories share the current posterior.
An archive record returning several signs is a richer interface and is not a
single binary probe here. Randomized or approximate answers, general adaptive
versus nonadaptive gaps, and joint storage--update--query--certification
frontiers remain outside the proposition. The formal decision tree allows a different probe after each binary answer. A leaf pads unused positions with a fixed response. The seven-probe construction and lower bound are checked separately.

\subsection{Scope of formal verification}\label{app:formal}

The proof archive identifies 135 named results in Lean 4.34.1. A named result may be a supporting identity, a general theorem or a finite certificate. Several results contribute to a single argument. Table~\ref{tab:formal-coverage} describes the mathematical content of the checks. The archive gives each statement, its axiom dependencies and the digest of its proof export.

The project modules were replayed against their compiled imports. A separate checker, Nanoda, checked the exported declarations with their dependencies. The permitted axiom list consists of propositional extensionality, classical choice and the quotient soundness principle. A source control asks Lean to establish $0=1$ and must fail. A separate control removes the permitted axioms from each export check and requires rejection.

The distinction between a formal model and its interpretation matters throughout. The matching proof enumerates fifteen matchings and twenty triples. It establishes identification within the stated family. The bank bound models a uniform permutation of paired slots, with an unused slot for an odd number of edges. The bounds concern that sampling law. No proof is offered that a numerical optimization routine implements exact real dynamics, that reports in an empirical corpus are independent, or that a timing measurement transfers to another machine.
\clearpage
\begingroup
\small
\renewcommand{\arraystretch}{1.06}
\begin{longtable}{L{.23\linewidth}L{.27\linewidth}L{.40\linewidth}}
\caption{Which parts of each argument were checked in Lean? The middle column summarizes the formal results. The last column identifies the remaining assumptions and limits.}\label{tab:formal-coverage}\\
\toprule
Result & Checked in Lean & Assumptions and scope\\
\midrule
\endfirsthead
\toprule
Result & Checked in Lean & Assumptions and scope\\
\midrule
\endhead
\bottomrule
\endfoot
Accommodation and assay & Weighted preference, contraction, fixed imprint, image, support and sharp variation bound & Fixed positive weights and exact arithmetic. Idempotence is assumed where needed. A finite stopping rule can violate it.\\[3pt]
Attempts and reuse & Survival product, root comparison, expectation order, cache gain and amortization & Independent trials for the survival product. The cache argument uses a common unit for cost and loss.\\[3pt]
Changed targets & Exponential moment by coordinate swaps, joint bank tail and expected gain & The bank precedes the permutation. The proposal may depend on it. The covariance calculation takes common diagonal and off-diagonal moments as inputs.\\[3pt]
Current utilities & Cut counts, marginal recovery and injectivity of a log-linear law & The six-vertex enumeration and the positive exponential family enter explicitly. Identification need not hold outside this family.\\[3pt]
Withdrawal & Common optimum, disjoint revised actions, minimax bound and attainment & Two opposite witnesses, one disputed edge and a specified reward vector. The minimax proof includes randomized choices over all twenty actions.\\[3pt]
Ordered histories & Latest version, aggregate replay and order invariance & Fixed contributions by source and version. Reinterpreting surviving evidence requires a separate update rule.\\[3pt]
Storage and probes & Response classes, deletion capacity, adaptive transcripts and the seven-probe optimum & Exact autonomous decoding. The probe bound is for the whole signature.\\[3pt]
Source reliability & Mixture algebra, log-loss decomposition, count law, factorization, parity and masking & The log-loss calculation assumes consistent conditional probabilities. The tracking comparison uses simulated paths.\\[3pt]
Retrieval limits & Chord feasibility and rounding, price witnesses, budget census and library size bounds & The four-bit frontier is an input \cite{candler}. The checks concern the 288 cost pairs and selection among ready designs. They do not rebuild the underlying indexes.\\
\end{longtable}
\endgroup
\clearpage
\phantomsection

\end{document}